\documentclass[12pt,a4paper]{article}
\ifdefined\pdfinfoomitdate
\fi
\ifdefined\pdfsuppressptexinfo
\fi
\ifdefined\pdftrailerid
  \pdftrailerid{}
\fi

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable,tabularx}
\usepackage{geometry}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}

\newcommand{\calB}{\mathcal B}
\newcommand{\calL}{\mathcal L}
\newcommand{\calA}{\mathcal A}
\newcommand{\eps}{\varepsilon}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\UAG}{\operatorname{UAG}}

\newcommand{\Orb}[1]{\mathcal O_{#1}}
\newcommand{\units}[1]{U_{#1}}
\newcommand{\angles}[1]{\langle #1\rangle}

\newcommand{\Adeg}[2]{A_{#1}(#2)}
\newcommand{\depth}{\delta}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newenvironment{proofboundary}
  {\begin{quote}\small\textbf{Scope boundary.} }
  {\end{quote}}

\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{C}{>{\centering\arraybackslash}p{1.6cm}}

\hypersetup{
  hypertexnames=false,
  pdftitle={Autocorrelation Phase Lattices on Cyclic Groups: Unit Supports, 2pq Orbit Profiles, and Binary Reconstruction},
  pdfauthor={Oleksiy Babanskyy},
  pdfsubject={higher-order autocorrelations, zero-sum lattices, Galois realization, local separating degree, and set reconstruction},
  pdfkeywords={autocorrelation, cyclic group, zero-sum lattice, Galois descent, rational signal, integer signal, separating invariant, phase retrieval, set reconstruction, analytical deck}
}

\title{Autocorrelation Phase Lattices on Cyclic Groups:\\
Unit Supports, $2pq$ Orbit Profiles, and Binary Reconstruction}
\author{Oleksiy Babanskyy}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For a finite cyclic group and an exact Fourier support $S$, we study the
lattice $\calL_{\le d}(S)$ generated by zero-sum relations of length at most
$d$ inside the full relation lattice $K(S)$.  Its closing degree is both a
local separating degree and the order at which every invisible phase ratio
becomes a translation character.  For the exact unit support of every even
cyclic group, we compute
\[
 \Z^{\units n}/\calL_{\le4}(\units n)\cong
 \begin{cases}
   \Z/n\Z,&3\nmid n,\\
   \Z\oplus\Z/(n/6)\Z,&6\mid n.
 \end{cases}
\]
Moreover $\calL_{\le5}(\units n)=\calL_{\le4}(\units n)$.  Thus fourth- and
fifth-order rational ambiguity coincide: fourth order reconstructs up to
translation when $3\nmid n$, while for $n=6m$ the complete surviving family
has normalized ratios parameterized by norm-one elements of $\Q(\zeta_6)$,
modulo the residual translation subgroup $\mu_6$; order six closes it.
For $n=2pq$ with distinct odd primes, we classify every nonempty
$\Aut(C_n)$-stable support.  The distributions of these 255 supports by
closing degree are
\[
 (1,2,154,80,4,14)\quad(p=3),\qquad
 (1,2,154,92,4,2)\quad(p,q\ge5).
\]
The proof uses seven local CRT presentations, cubic and quartic Skeletons,
and explicit depth-five and depth-six obstructions.  Galois-equivariant
lower-bound ratios show that the lattice, rational-signal and integer-signal
closing degrees coincide on every stable support.  Finally, for binary
indicators, a supportwise crosswalk and a uniform exclusion of all deep
supports give $r_{\rm set}(C_{2pq})=4$ under translations.  The value is also
four for the same oriented analytical deck when outputs are identified up to
translation or reflected translation.

\end{abstract}



\smallskip
\noindent\footnotesize Copyright \textcopyright\ 2026 Oleksiy Babanskyy.
The repository's MIT license applies to the assurance software, not to this
manuscript.  This Hexagon version is distributed under the
Creative Commons Attribution 4.0 International license (CC BY 4.0).
\normalsize

\section{Introduction and exact results}\label{sec:intro}

Higher-order autocorrelations are translation invariants built from products of
a function along several shifted copies.  Their use in pattern recognition and
periodic reconstruction has a long history
\cite{AdlerKonheim1962,McLaughlinRaviv1968,ChazanWeiss1970,
KakaralaIverson1993}.  On a finite
cyclic group, the Fourier transform converts an order-$k$ autocorrelation into
products over zero-sum $k$-tuples.  This makes reconstruction below the
classical global order-six line of Gr\"unbaum--Moore
\cite{GrunbaumMoore1995} a problem about the integral generation of zero-sum
relations.

The answer depends sharply on the exact Fourier support.  For a support
$S\subset C_n$, let $\calL_{\le d}(S)$ be generated by the nonnegative
zero-sum multiplicity vectors of length at most $d$, and let $K(S)$ be the full
integral relation lattice.  We call
\[
 \depth(S)=\min\{d:\calL_{\le d}(S)=K(S)\}
\]
the local closing degree.  Section~\ref{sec:zero-sum} identifies it with the
maximum separating-atom length on $S$, using the established quotient-group
language of Schefler--Zhao--Zhong
\cite{ScheflerZhaoZhong2026}.  Section~\ref{sec:phase} explains why the same
lattice controls phase ratios invisible to autocorrelations.

We compute this object in two directions.  The first is a signal-level theorem
and complete ambiguity parametrization for the exact unit support of every
even cyclic group.  The second is a complete supportwise classification when
the group order is $2pq$, together with exact rational and integer thresholds
and explicit lower-bound pairs on every stable support of depth greater than
one.  The sole depth-one support is direct.  Their common row is the unit orbit.

\subsection{The orbit-stable classification}

Let $p<q$ be distinct odd primes.  The automorphism orbits in $C_{2pq}$ are the
eight element-order classes $\Orb d$ for $d\mid2pq$.  Hence a rational Fourier
support, which is stable under the Galois action, is a union of these eight
orbits and there are $2^8-1=255$ nonempty possibilities.

\begin{theorem}[Orbit-stable profiles]\label{thm:profiles}
For $n=2pq$, the numbers of nonempty $\Aut(C_n)$-stable supports of local
closing degree $1,\ldots,6$ are
\[
 (1,2,154,80,4,14)\qquad\text{if }p=3,
\]
and
\[
 (1,2,154,92,4,2)\qquad\text{if }p,q\ge5.
\]
Equivalently, these are the distributions of the maximum separating-atom
length on the stable supports.  In both regimes the orbit-stable local maximum
is six.
\end{theorem}

For $A\in\{\Q,\Z\}$, let $\depth_A(S)$ be the least $d\ge1$ such that any two
$A$-valued signals with exact Fourier support $S$ and equal autocorrelations
of orders $1,\ldots,d$ differ by a translation.  The phase-ratio bridge gives
the upper bounds $\depth_{\Z}(S)\le\depth_{\Q}(S)\le\depth(S)$.  The reverse
bounds require arithmetic realizations of the lattice obstructions and are
the content of the following theorem.

\begin{theorem}[Uniform rational and integer realization]
\label{thm:uniform-descent}
Let $n=2pq$, where $p<q$ are distinct odd primes.  For every nonempty
$\Aut(C_n)$-stable exact Fourier support $S$,
\[
 \depth_{\Z}(S)=\depth_{\Q}(S)=\depth(S).                  \tag{1.0}
\]
Thus the rational-signal and integer-signal reconstruction profiles are the
two profiles in Theorem~\ref{thm:profiles}.  Equivalence is by translation
only.
\end{theorem}

For a subset $A\subset C_n$, its analytical ordered $k$-deck is (3.1) with
$f=\mathbf1_A$.  Let $r_{\rm set}(C_n)$ be the least $d$ for which this
$d$-deck determines every subset up to translation.  Indicators are
idempotent, so zero shifts make the exact $d$-deck contain every lower deck;
this fact is special to the binary class.  Lemma~\ref{lem:pebody-deck-crosswalk}
shows, including for the empty set and sets of size below $d$, that this is
exactly Pebody's cumulative necklace-deck convention rather than a different
analytical reconstruction problem.

\begin{theorem}[Binary reconstruction in the $2pq$ family]
\label{thm:set-reconstruction}
If $p<q$ are distinct odd primes, then
\[
                     r_{\rm set}(C_{2pq})=4.                \tag{1.0a}
\]
The upper bound follows by combining the supportwise phase-lattice criterion
with a binary exclusion of every depth-five and depth-six support.  The lower
bound is the published even-order three-deck obstruction of
Keleti--Kolountzakis \cite{KeletiKolountzakis2006}.
\end{theorem}

Pebody determined the multiset reconstruction numbers of finite abelian
groups and obtained the general cyclic set bound six
\cite[Theorems~2.1--2.2 and Lemma~9.3]{Pebody2004}.  Combining his comparison of set and multiset
reconstruction with the multiset classification and the even-order lower
bound of Keleti--Kolountzakis already gives
\[
 r_{\rm set}(C_{2^a})=4\quad(a\ge4),\qquad
 r_{\rm set}(C_{2\ell^k})=4
 \quad(\ell>3\text{ prime},\ 2\ell^k>10).                 \tag{1.0b}
\]
Pebody later conjectured value four for every even cyclic order greater than
ten and reported that his method covered many even orders, including every
one below $240$ \cite{Pebody2007}.  Theorem
\ref{thm:set-reconstruction} adds the arithmetically disjoint squarefree
family $2pq$, with two distinct odd prime factors, inside that conjectural
line; no absolute priority or firstness assertion is made.

The proof is uniform in the primes.  It does not arise from interpolation of
finite atlases.  We first compute the cumulative degree-two, degree-three and
degree-four presentations of seven nonzero CRT boxes.  Exactly nineteen cubic
box-count patterns can occur.  Five propagation lemmas convert them into a
ten-clause criterion selecting exactly 77 of the 127 nonempty seven-box masks;
ten explicit defect families prove the converse.  At order four, fourteen
connector types reduce the generic branch to complete primary-coordinate
graphs and the $p=3$ branch to a fixed six-coordinate integral presentation.
The remaining masks are two depth-five bridges and one or seven depth-six
critical bases.  Adding the optional zero orbit doubles every base row and
gives the two displayed profiles.

The ordinary separating Noether number is a different invariant: it maximizes
over modules and supports, and its exact finite-abelian value belongs to the
separating-invariant literature \cite{Huang2026}.  Theorem~\ref{thm:profiles}
is a supportwise distribution restricted to the eight order orbits of one
cyclic group.

There is also a closer general framework.  Domokos characterizes separating
monomials by integral generation of zero-sum sequence monoids, first for
diagonalizable actions and then, over non-closed fields, by imposing the
criterion on every Galois-stable character subset
\cite{Domokos2023,Domokos2026}.  That criterion explains why the stable
supports considered here are the natural local objects.  It does not give the
least truncation degree for any prescribed support, the ten-clause Cubic
Skeleton, either arithmetic profile, or the exact unit-support quotient.
Theorem~\ref{thm:profiles} computes precisely this supportwise layer for the
regular representation of $C_{2pq}$.

\subsection{Exact unit supports}

Write $\units n=(\Z/n\Z)^\times$.  The second theorem begins with an integral
dichotomy and then performs the Galois descent needed for rational signals.

\begin{theorem}[Even unit-support dichotomy and signal classification]
\label{thm:unit-main}
Let $n$ be even.
\begin{enumerate}
\item The fourth-order quotient is
\[
 \Z^{\units n}/\calL_{\le4}(\units n)\cong
 \begin{cases}
 C_n,&3\nmid n,\\
 \Z\oplus C_{n/6},&6\mid n.
 \end{cases}                                                   \tag{1.1}
\]
If $6\mid n$, then $\calL_{\le6}(\units n)=K(\units n)$.
In every even modulus,
$\calL_{\le5}(\units n)=\calL_{\le4}(\units n)$.
\item If $3\nmid n$, every two rational-valued signals with exact Fourier
support $\units n$ and equal autocorrelations through order four differ by a
translation.
\item If $n=6m$, every pair with exact support $\units n$ and equal data
through order four has, after translating the second signal, the form
\[
 \widehat f(u)=\sigma_u(\alpha),\qquad
 \widehat g(u)=\sigma_u(z\alpha),                              \tag{1.2}
\]
where $\alpha\in\Q(\zeta_n)^\times$ and
$z\in\Q(\zeta_6)^\times$ satisfies $z\overline z=1$.  Conversely every pair
in \emph{(1.2)} agrees through order five, and hence through order four.
Normalized parameters are
translation-equivalent exactly modulo $\mu_6$, and equality at order six is
equivalent to $z^6=1$.
\end{enumerate}
\end{theorem}

The integral calculation uses a universal ambient group for the sifted set
\[
 T_{q,c}=\{t\in C_q:\gcd(1+ct,q)=1\}.
\]
It is a concrete use of the Freiman-homomorphism framework of Konyagin--Lev and
Grynkiewicz \cite{KonyaginLev2000,Grynkiewicz2013}.  The exceptional free
direction is not an arbitrary cyclotomic effect: it is the second admissible
class modulo three.  After translation and rational descent, the relative
phase lies in the quadratic subfield even though the common amplitude ranges
over the full cyclotomic field.

\begin{corollary}[The common unit row]\label{cor:unit-row}
For $n=2pq$, the unit support is the single orbit
$\units{2pq}=\Orb{2pq}$.  Its closing degree is
\[
 \depth(\units{2pq})=
 \begin{cases}
 6,&p=3,\\
 4,&p,q\ge5.
 \end{cases}
\]
Theorem~\ref{thm:profiles} and Theorem~\ref{thm:unit-main} therefore agree on
their literal common support.
\end{corollary}

\begin{corollary}[$\units{30}$]\label{cor:u30-intro}
For exact support $\units{30}$, formula \emph{(1.2)} is the complete rational
classification through both orders four and five.  The larger field
$\Q(\zeta_{30})$
enlarges the common amplitude $\alpha$, while the relative phase remains in
the norm-one torus of $\Q(\zeta_6)$.
\end{corollary}

This specializes to the question raised by Agulnick--Busick-Warner
\cite{AgulnickBusickWarner2026}; Section~\ref{sec:signals} gives the precise
comparison.  The Fourier monomial and Galois criteria used in passing from
lattices to signals are due to Casper--Orozco
\cite{CasperOrozco2026}.

\subsection{Claim levels and organization}

The distinction between the two headline conclusions is binding.  On the
unit support, all surviving lattice characters are classified and rationally
realized.  On all 255 supports, we determine the exact rational and integer
thresholds; whenever the depth exceeds one, we construct at least one
Galois-equivariant lower-bound ratio for the failure immediately below
closure.  The sole depth-one support is handled directly.  We do not classify
the complete rational ambiguity torus on every atlas row.

Sections~\ref{sec:zero-sum}--\ref{sec:signals} establish the common dictionary
and the unit-support theorem.  Sections~\ref{sec:boxes}--\ref{sec:profiles}
prove the $2pq$ lattice classification.  Section~\ref{sec:galois} constructs
the nontrivial supportwise rational and integer lower-bound pairs and proves
Theorem~\ref{thm:uniform-descent}.  Section~\ref{sec:set-reconstruction}
specializes the classifier to binary indicators, proves
Theorem~\ref{thm:set-reconstruction}, and records the oriented-deck
translation/reflection corollary.  Section~\ref{sec:interpretation} returns
to autocorrelation and literature boundaries.  The appendices record the full
connector and Boolean tables and separate computational assurance from proof.

\begin{proofboundary}
No absolute priority or firstness assertion is made.  The binary phase/deck
crosswalk is part of the Pebody--Gr\"unbaum--Moore--Simon lineage, and the
even three-deck lower bound is imported from Keleti--Kolountzakis.  The
generic critical
support used later is the sharpness family of Casper--Orozco; the global
sixth-order line and the ratio-character method have earlier sources.  The
general non-closed-field separating criterion is Domokos's.  The contribution
certified here is the displayed fixed-support theorem chain, its exact
supportwise classification, and the explicit Galois-equivariant realization
of every nontrivial lower-bound layer.
\end{proofboundary}

\section{Zero-sum lattices and local separating degree}\label{sec:zero-sum}

Let $G$ be a finite abelian group and let $\varnothing\ne S\subset G$.  Write
\[
 \calB(S)=\left\{a\in\N_0^S:\sum_{s\in S}a_s s=0\right\}
\]
for the zero-sum sequence monoid.  Its atoms are denoted by $\calA(S)$.  For
$d\ge1$, let $\calB(S)_{\le d}$ be the submonoid generated by atoms of length
at most $d$.  The integral relation lattice is
\[
 K(S)=\ker\left(\Z^S\longrightarrow\angles S\right),\qquad
 (a_s)\longmapsto\sum_s a_s s,
\]
and $\calL_{\le d}(S)$ is generated by all nonnegative zero-sum vectors of
length at most $d$.

Using all rows of length at most $d$ or only atoms of length at most $d$ is
equivalent at the integral level.  A reducible zero-sum sequence factors as a
sum of shorter zero-sum sequences and adds no new generator beyond its atoms.
We retain the row language in coordinate proofs because one autocorrelation
monomial naturally gives one row; the atom language is the bridge to
separating invariants.

For reference, the objects used throughout are separated in
Table~\ref{tab:objects}.  In particular, $A_d(S)$ contains the finite target
coordinates as well as the obstruction; it should not be called the ambiguity
group.

\begin{table}[ht]
\centering
\small
\begin{tabularx}{\textwidth}{@{}p{3.2cm}YY@{}}
\toprule
Object & Definition & Role\\
\midrule
$\calB(S)$ & Nonnegative zero-sum sequences & Monoid of Fourier monomial
indices\\
$K(S)$ & Full integral kernel in $\Z^S$ & All additive relations on the
support\\
$\calL_{\le d}(S)$ & Span of zero-sum rows through length $d$ & Relations
visible to bounded autocorrelations\\
$A_d(S)$ & $\Z^S/\calL_{\le d}(S)$ & Universal ambient presentation\\
$K(S)/\calL_{\le d}(S)$ & Kernel of $A_d(S)\to\angles S$ & Integral
obstruction lattice\\
$\Hom(K/\calL_{\le d},\C^\times)$ & Character dual of the obstruction &
Complex phase ambiguity modulo translations\\
$\depth(S)$ & Least $d$ with $\calL_{\le d}=K$ & Local closing/separating
degree\\
\bottomrule
\end{tabularx}
\caption{Notation and logical roles.}\label{tab:objects}
\end{table}

For a cancellative monoid $M$, write $\mathsf q(M)$ for its quotient group.
The next proposition is the precise bridge between the lattice used here and
the separating-atom filtration of Schefler--Zhao--Zhong
\cite{ScheflerZhaoZhong2026}.

\begin{proposition}[Group-completion dictionary]\label{prop:dictionary}
For every $S$ and $d$,
\[
 \calL_{\le d}(S)=\mathsf q(\calB(S)_{\le d}),
 \qquad
 K(S)=\mathsf q(\calB(S)),                                   \tag{2.1}
\]
where both quotient groups are viewed in $\Z^S$.  Consequently
\[
 \depth(S)=\max\{|A|:A\in\calA_{\mathrm{sep}}(S)\},           \tag{2.2}
\]
the maximum length of a separating atom over $S$.
\end{proposition}

\begin{proof}
Every nonnegative zero-sum vector of length at most $d$ factors into atoms,
each of length at most $d$.  Conversely, each atom of length at most $d$ is
one of the rows generating $\calL_{\le d}(S)$.  Taking integral differences
gives the first identity in (2.1).

The inclusion $\mathsf q(\calB(S))\subset K(S)$ is immediate.  For the reverse
inclusion, let $x=x^+-x^-\in K(S)$.  The two nonnegative parts have the same
group sum, say $h\in\angles S$.  Since the finite group $\angles S$ is
generated by $S$, there is a nonnegative vector $c\in\N_0^S$ with group sum
$-h$: begin with an integral expression and add suitable multiples of element
orders to make every coefficient nonnegative.  Then $x^++c$ and $x^-+c$ lie
in $\calB(S)$ and their difference is $x$.

By Definition 2.5 of \cite{ScheflerZhaoZhong2026}, a separating atom is an
atom not contained in the quotient group generated by shorter atoms.  The
same source proves that separating atoms generate the full quotient group.
Thus the least truncation degree generating $K(S)$ is their maximum length,
which is (2.2).
\end{proof}

The proposition does not require $S=-S$.  This is useful because it separates
the algebraic dictionary from Fourier rationality.  When $S$ is the exact
support of a rational-valued signal, Galois stability later implies $S=-S$,
but no symmetry hypothesis is needed in Proposition~\ref{prop:dictionary}.

Domokos's lattice criterion for diagonalizable actions states the same
generation principle at the level of coordinate subrepresentations
\cite[Theorem~1.3]{Domokos2023}.  Its non-closed-field extension requires the
criterion on every Galois-stable character subset of the regular
representation \cite[Theorem~5.4]{Domokos2026}.  We use that result as the
general field-theoretic boundary, not as a source of the numerical profiles:
our local invariant asks for the \emph{least} $d$ generating the group
completion on each prescribed stable support.  Sections~\ref{sec:boxes}--
\ref{sec:profiles} compute that truncation exactly for all $255$ supports of
$C_{2pq}$.

\begin{example}[The first two profile rows]
For $S=\{0\}$, the vector $e_0$ is a length-one zero sum, so
$K(S)=\calL_{\le1}(S)$ and $\depth(S)=1$.  For the nonzero order-two orbit
$S=\Orb2$, the map $\Z e\to C_2$ has kernel $2\Z e$ and its first
nonnegative generator is the pair row $2e$.  Hence $\depth(S)=2$.  These are
the mechanisms behind the first two entries of both profiles.
\end{example}

\subsection{Ambient and obstruction quotients}

Define
\[
 \Adeg dS=\Z^S/\calL_{\le d}(S).
\]
There is an exact sequence
\[
 0\longrightarrow K(S)/\calL_{\le d}(S)
 \longrightarrow\Adeg dS
 \longrightarrow\angles S\longrightarrow0.                  \tag{2.3}
\]
The middle group is convenient for presentations.  The left group is the
obstruction to closing at degree $d$.  Its complex character group is the
phase ambiguity modulo translations.  These three objects will be kept
distinct throughout.

If $A_d(S)$ is finite, (2.3) gives the index identity
\[
 [K(S):\calL_{\le d}(S)]
 =\frac{|A_d(S)|}{|\angles S|}.                              \tag{2.3a}
\]
If $A_d(S)$ has a free summand, the obstruction does as well.  The later
proofs retain explicit presentations rather than using only (2.3a), because a
presentation identifies both the obstruction generator and the row that
eventually kills it.

For later comparison, define the support-restricted orbit-stable maximum
\[
 \beta_{\mathrm{orb}}(G)=
 \max\{\depth(S):\varnothing\ne S\subset G,\ \alpha S=S
       \text{ for every }\alpha\in\Aut(G)\}.                  \tag{2.4}
\]
This is only working notation.  It is not the ordinary separating Noether
number $\beta_{\mathrm{sep}}(G)$ studied in
\cite{ScheflerZhaoZhong2026,Huang2026}.  Theorem~\ref{thm:profiles} states
that (2.4) equals six for $C_{2pq}$ and gives the complete distribution below
that maximum.

The stability restriction is substantial.  Without it one may choose small
supports whose relation lattices close much later, but such supports cannot
be exact Fourier supports of rational signals.  Thus (2.4) is adapted to the
rational Fourier problem and is not a new name for the unrestricted
separating Noether number.

\subsection{The zero-sum face picture}

Let $\Delta_S$ be the coordinate face of the standard simplex supported on
$S$, and let $\Lambda_G$ impose the integral congruence
$\sum_s a_s s=0$.  A zero-sum sequence of length $m$ supported in $S$ is
exactly a lattice point of
\[
 m\Delta_S\cap\Lambda_G.                                    \tag{2.5}
\]
Indeed, the simplex equation is $\sum_s a_s=m$, nonnegativity gives the face,
and membership in $\Lambda_G$ is the zero-sum condition.  This is the
support-face identity used in the zero-sum-polytope theory of
Han--Wang--Zhang--Zhang \cite{HanWangZhangZhang2026}.  Our question is not to
count the points in (2.5), but to ask at which dilation their integral span
generates the full relation lattice.

This is generation rather than enumeration.  Ehrhart-type data count the
zero-sum sequences at each length; the closing degree asks when their integral
combinations span every relation.  Many short rows may be redundant, while a
single separating atom can delay closure.  The two Skeleton arguments below
replace large row lists by a small set of functional consequences whose span
is proved uniformly.

There is also an equivariance distinction.  A setwise $\Aut(G)$-stable face
need not consist of fixed lattice points: automorphisms may permute its
coordinates.  We classify generation on stable supports.  We do not require
each zero-sum sequence or multiplicity vector to be fixed by the action.

\section{Autocorrelation phase lattices}\label{sec:phase}

Write $C_n=\Z/n\Z$ additively and fix $\zeta_n=e^{2\pi i/n}$.  For
$f:C_n\to\C$, use the Fourier convention
\[
 \widehat f(s)=\sum_{x\in C_n}f(x)\zeta_n^{-sx}.
\]
The order-$k$ autocorrelation is
\[
 M_k(f;t_1,\ldots,t_{k-1})
 =\sum_{x\in C_n}f(x)f(x+t_1)\cdots f(x+t_{k-1}).             \tag{3.1}
\]

Our convention counts the number of signal factors: $M_1(f)=\sum_x f(x)$,
$M_2$ is the usual periodic autocorrelation, and the bispectrum is the Fourier
transform of $M_3$.  This normalization matters when comparing order bounds
across the literature.

Taking the Fourier transform of (3.1) in all shift variables gives, up to the
fixed normalization power of $n$,
\[
 \widehat M_k(f;s_1,\ldots,s_{k-1})
 =\widehat f(-s_1-\cdots-s_{k-1})
   \prod_{j=1}^{k-1}\widehat f(s_j).                         \tag{3.2}
\]
Thus the relevant monomials are indexed by ordered zero-sum $k$-tuples.
Passing from an ordered tuple to its multiplicity vector loses no equation,
because the product is commutative.  This elementary identity is the reason
the monoid $\calB(S)$, rather than merely the set of distinct subset sums,
governs the problem.

We use two results of Casper--Orozco \cite{CasperOrozco2026}.  First, equality
of (3.1) is equivalent to equality of Fourier products over zero-sum
$k$-tuples.  Second, $f$ is rational-valued precisely when its Fourier
transform is Galois equivariant:
\[
 \widehat f(as)=\sigma_a(\widehat f(s))
 \qquad(a\in(\Z/n\Z)^\times).                               \tag{3.3}
\]
The earlier bispectral literature often numbers the order by one fewer Fourier
factor; in particular the convention in \cite{KakaralaIverson1993} is shifted
relative to (3.1).

For clarity, the rationality assertion can also be seen directly.  If
$f(x)\in\Q$, applying $\sigma_a$ termwise to the Fourier sum replaces
$\zeta_n^{-sx}$ by $\zeta_n^{-asx}$ and gives (3.3).  Conversely, if a
Fourier vector is equivariant and is zero on a Galois-stable complement, the
inverse transform
\[
 f(x)=\frac1n\sum_{s\in C_n}\widehat f(s)\zeta_n^{sx}        \tag{3.4}
\]
is fixed by every $\sigma_a$, hence lies in $\Q$.  We will use this converse
in Sections~\ref{sec:signals} and~\ref{sec:galois}.

\begin{lemma}[Exact support from order two]\label{lem:support}
If two real-valued signals have equal second autocorrelations, then their
Fourier transforms have the same zero set.
\end{lemma}

\begin{proof}
Reality gives $\widehat f(-s)=\overline{\widehat f(s)}$.  The zero-sum pair
$(s,-s)$ therefore contributes $|\widehat f(s)|^2$.  Equality of all such
products determines exactly which coefficients vanish.
\end{proof}

\begin{proposition}[Phase-ratio bridge]\label{prop:ratio}
Let $f,g:C_n\to\Q$ have common exact Fourier support $S$, and put
$r_s=\widehat g(s)/\widehat f(s)$.  The autocorrelations agree through order
$d$ if and only if
\[
 r^a=\prod_{s\in S}r_s^{a_s}=1
 \qquad\text{for every }a\in\calL_{\le d}(S).                \tag{3.5}
\]
Translation ratios are exactly the characters of $\Z^S$ that kill $K(S)$.
Thus $\calL_{\le d}(S)=K(S)$ if and only if every complex ratio invisible
through order $d$ is a translation ratio.
\end{proposition}

\begin{proof}
By the Fourier monomial criterion, equality through order $d$ means equality
of the products over all zero-sum tuples of length at most $d$.  A tuple
meeting $C_n\setminus S$ makes both products zero.  On a tuple contained in
$S$, every coefficient is nonzero, so division is legitimate and gives (3.5)
for its multiplicity vector.  The map $a\mapsto r^a$ is a homomorphism
$\Z^S\to\C^\times$, hence it kills the bounded nonnegative rows exactly when
it kills their integral span.

If $g(x)=f(x+y)$, the Fourier shift rule gives
$r_s=\zeta_n^{ys}$.  The quotient map $\Z^S\to\angles S$ has kernel $K(S)$,
so the characters killing $K(S)$ are the characters of $\angles S$.  The
translation ratios have the same cardinality $|\angles S|$ and therefore
exhaust this character group.
\end{proof}

\begin{proposition}[Direct Galois realization]\label{prop:direct-realization}
Let $S\subset C_n$ be Galois-stable and let
$r:S\to\Q(\zeta_n)^\times$ satisfy
\[
 r_{as}=\sigma_a(r_s)\quad(a\in\units n),\qquad
 r^c=1\quad(c\in\calL_{\le d}(S)).                         \tag{3.7}
\]
If $r$ is not a translation ratio, then there are rational-valued signals,
and also integer-valued signals, with exact Fourier support $S$, equal
autocorrelations through order $d$, and not related by translation.
\end{proposition}

\begin{proof}
Set $\widehat f=1$ and $\widehat g=r$ on $S$, and set both transforms to zero
off $S$.  Stability and the first identity in (3.7) make the two Fourier
vectors Galois equivariant, so (3.3)--(3.4) give rational-valued signals.
Every displayed coefficient on $S$ is nonzero, hence the Fourier support is
exactly $S$.  The second identity and Proposition~\ref{prop:ratio} give equal
autocorrelations through order $d$, while the hypothesis on $r$ excludes a
translation.

Choose one positive common denominator $D$ for all values of $f$ and $g$.
Then $Df,Dg$ are integer-valued.  Their order-$k$ autocorrelations are both
multiplied by $D^k$, their exact Fourier supports are unchanged, and a
translation between them would divide by $D$ to a translation between
$f,g$.  Thus the same ratio supplies both arithmetic lower bounds.
\end{proof}

There is a useful exact-sequence version of the same argument.  Applying
$\Hom(-,\C^\times)$ to (2.3) is exact because $\C^\times$ is divisible.  It
gives
\[
 1\longrightarrow\widehat{\angles S}
 \longrightarrow\Hom(A_d(S),\C^\times)
 \longrightarrow\Hom(K(S)/\calL_{\le d}(S),\C^\times)
 \longrightarrow1.                                         \tag{3.6}
\]
The first term is the translation-character subgroup.  The last term is the
residual complex phase ambiguity.  Formula (3.6) also explains why the
integral obstruction itself and the phase group are dual objects, not the
same object.  A free summand in $K/\calL$ produces a copy of $\C^\times$;
a $C_m$ summand produces $\mu_m$.

\begin{example}[Why exact support is a hypothesis]
Suppose a zero-sum tuple contains a frequency at which both Fourier
coefficients vanish.  Its monomial equality is then $0=0$ and imposes no
condition on ratios at the other frequencies.  One cannot divide the tuple
equation and then silently discard the zero.  Lemma~\ref{lem:support} first
identifies the common exact support; Proposition~\ref{prop:ratio} divides only
after restricting to it.
\end{example}

The propositions separate two arithmetic tasks.  The lattice calculation
classifies all complex multiplicative ratios.  On the unit support,
Section~\ref{sec:signals} classifies the complete rational family.  For all
stable $C_{2pq}$ supports, Section~\ref{sec:galois} constructs a
Galois-equivariant ratio whenever the lattice has not yet closed.  That is
enough to determine the exact rational and integer thresholds, without
parametrizing every rational ambiguity torus.

\begin{remark}[Translations versus reflection]
The equivalence throughout the paper is translation only.  Reflection sends
$s$ to $-s$ in frequency and is not quotiented unless it happens to coincide
with a translation on a particular signal.
\end{remark}

The ratio-character method and CRT patching already occur in the classical
cyclic work of Gr\"unbaum--Moore \cite{GrunbaumMoore1995}.  Our later use is a
support-sensitive integral classification, not a claim of ownership of that
method.

\section{The unit-support lattice for every even modulus}\label{sec:units}

We now compute the integral quotient in Theorem~\ref{thm:unit-main}.  The
main input is a universal ambient group for a sifted arithmetic progression.
For $q\ge1$ and $c\in\Z$, put
\[
 T_{q,c}=\{t\in C_q:\gcd(1+ct,q)=1\}.
\]
For $T\subset C_q$, let $\UAG(T)$ be the quotient of $\Z^T$ by the Freiman
rows
\[
 e_a+e_b-e_{a'}-e_{b'}\qquad(a+b=a'+b'\text{ in }C_q).
\]
This is the universal target for Freiman homomorphisms on $T$, in the sense of
Konyagin--Lev and the structural additive literature
\cite{KonyaginLev2000,Grynkiewicz2013}.

Call a prime divisor of $q$ \emph{restricting} if it does not divide $c$.
Let $d$ be the product of the restricting primes below five.  In the
application $d\in\{1,2,3,6\}$.

\begin{theorem}[Sifted universal ambient group]\label{thm:sifted-uag}
Assume every restricting prime not dividing $d$ is at least five.  Then
\[
 \UAG(T_{q,c})\cong \Z^{\varphi(d)}\oplus C_{q/d}.            \tag{4.1}
\]
\end{theorem}

\begin{proof}
Write $T=T_{q,c}$.  If $s,s'\in dC_q$, the Chinese remainder theorem supplies
$x$ such that
\[
 x,x+s\in T,\qquad x,x+s,x+s+s'\in T.                       \tag{4.2}
\]
Indeed, at a prime dividing $d$ these points occupy one residue class and we
avoid its unique forbidden class.  At every other restricting prime there
are at most three forbidden classes, while the prime has size at least five.
The choices lift through prime powers and then combine by CRT.

At a restricting prime power $\ell^a\Vert q$, membership in $T$ excludes one
residue class modulo $\ell$, not one class modulo $\ell^a$.  We first choose
$x$ modulo $\ell$ outside the at most three forbidden classes and then lift it
arbitrarily modulo $\ell^a$.  At a nonrestricting prime, $\ell\mid c$, so
$1+cx$ is never zero modulo $\ell$ and no avoidance is needed.  This explains
why $d$ records small primes but not their exponents.

Let $W$ be the attained admissible classes modulo $d$; then $|W|=\varphi(d)$.
Every Freiman relation preserves the multiset of its two classes in $W$.
This point deserves an explicit local check.  Modulo two there is only one
admissible class, so preservation is automatic; this uniqueness is what makes
the cases $d=2,6$ work.  Modulo three there are two admissible classes, and
the three unordered two-element multisets have distinct sums.  Combining
these statements by CRT proves the assertion modulo $d$.  Consequently the
class-count functions descend to $\UAG(T)$.

The multiset conclusion is stronger than preservation of the total class
sum.  Modulo three, translate the admissible classes to $\{0,1\}$: the three
multisets $\{0,0\},\{0,1\},\{1,1\}$ have distinct sums $0,1,2$.  Modulo two,
there is only one admissible class.  The latter uniqueness, rather than a
generic two-class argument, is the load-bearing fact in the $d=2,6$ cases.

For $s\in dC_q$, define
\[
 \Delta(s)=[e_{x+s}]-[e_x],
\]
where $x,x+s\in T$.  The first part of (4.2) and
$(x+s)+y=x+(y+s)$ make this independent of $x$.  The three-point part gives
$\Delta(s+s')=\Delta(s)+\Delta(s')$.  Thus $D=\Delta(d)$ has order dividing
$q/d$.

Choose $t_w\in T$ in each $w\in W$.  Every generator has the normal form
\[
 [e_t]=[e_{t_w}]+\Delta(t-t_w).
\]
Define
\[
 \Psi(e_t)=\left(e_w,\frac{t-t_w}{d}\right)
       \in\Z^W\oplus C_{q/d}.                               \tag{4.3}
\]
Class-multiset preservation cancels the first coordinates of a Freiman row,
and equality of the original sums cancels the second.  Hence $\Psi$ descends.
It sends the chosen representatives onto the free basis and $D$ to $1$, so it
is surjective.  Conversely the displayed normal forms generate $\UAG(T)$;
an element in that form with zero image has every free coefficient and the
slope coefficient equal to zero.  Thus $\Psi$ is injective.
\end{proof}

Equivalently, a Freiman homomorphism $F:T_{q,c}\to A$ is determined by one
base value for every admissible class $w$ modulo $d$ and one additive slope
$D$ of order dividing $q/d$:
\[
 F(t)=F(t_w)+\frac{t-t_w}{d}D.                              \tag{4.4a}
\]
There is no relation among the $\varphi(d)$ base values before inverse pairs
are imposed.  In the unit application with $d=3$, the difference of the two
base values is precisely the exceptional free direction.

\subsection{Fourth-order dichotomy}

Write $n=2N$.  The bijection $t\mapsto u(t)=1+2t$ identifies
$T_{N,2}$ with $\units n$.  Negation corresponds to the involution
$\iota(t)=-1-t$.  There are no odd-length zero-sum rows on $\units n$:
an odd number of odd residues cannot sum to zero modulo the even integer $n$.

Modulo the inverse-pair rows, every zero-sum quadruple becomes a Freiman
relation.  More precisely, replacing the last two entries by their inverse
partners turns
\[
 u(a)+u(b)+u(c)+u(d)=0
\]
into $a+b=\iota(c)+\iota(d)$ in $C_N$, and the converse construction is
immediate.  Therefore
\[
 \Z^{\units n}/\calL_{\le4}(\units n)
 \cong\UAG(T_{N,2})/\angles{\text{inverse rows}}.             \tag{4.4}
\]

\begin{proposition}[All-even unit quotient]\label{prop:unit-lattice}
For every even $n$,
\[
 \Z^{\units n}/\calL_{\le4}(\units n)\cong
 \begin{cases}
 C_n,&3\nmid n,\\
 \Z\oplus C_{n/6},&6\mid n.
 \end{cases}                                                 \tag{4.5}
\]
Moreover $\calL_{\le5}(\units n)=\calL_{\le4}(\units n)$.
\end{proposition}

\begin{proof}
If $3\nmid n$, Theorem~\ref{thm:sifted-uag} gives
$\Z\oplus C_N$, with $e_t\mapsto(1,t)$.  An inverse row maps to $(2,-1)$.
Writing $A$ for the free generator and $B$ for the torsion generator, the
quotient has $B=2A$ and $2NA=0$, hence is $C_{2N}=C_n$.

If $n=6m$, the same theorem gives $\Z^2\oplus C_m$.  The free coordinates
count the admissible classes $0,2$ modulo three, which the involution swaps.
Every inverse row therefore has image $(1,1,\kappa)$ for one fixed
$\kappa\in C_m$.  The vector $(1,1)$ is primitive.  Quotienting eliminates
exactly one free generator, and its torsion component can be absorbed into
that eliminated generator.  The result is $\Z\oplus C_m$.  Finally the
parity observation preceding (4.4) excludes every odd row, proving the last
assertion.
\end{proof}

In the second branch, the torsion absorption can be made explicit.  Let
$A_0,A_2$ be the free basis vectors for the two admissible classes modulo
three and let $B$ generate $C_m$.  Replace $A_2$ by $A_2+\kappa B$.  This is
an automorphism of $\Z^2\oplus C_m$, and it changes the inverse row to the
primitive vector $A_0+A_2$.  Quotienting leaves
$\Z(A_0-A_2)\oplus C_m$.  Thus the apparently nonzero slope component of the
inverse row neither kills nor enlarges any torsion factor.

The target map supplies a useful check.  In the generic branch the surviving
generator maps to $1\in C_n$, so its order is exactly $n$.  In the exceptional
branch the surviving free difference maps to zero in the finite target and is
therefore a genuine obstruction, while the $C_m$ coordinate is the residual
translation coordinate.

\subsection{Degree-six closure}

Suppose $n=6m$ and set
\[
 v_t=1+6t,\qquad
 T_m=\{t\in C_m:\gcd(1+6t,m)=1\}.
\]
Then $\units{6m}=\{\pm v_t:t\in T_m\}$.  After the inverse rows, send
\[
 e_{v_t}\longmapsto(1,t),\qquad e_{-v_t}\longmapsto(-1,-t)
       \quad\text{in }\Z\oplus C_m.                         \tag{4.6}
\]
Every row of length at most five maps to zero.  Its first coordinate is the
difference between the numbers of residues congruent to $1$ and $-1$ modulo
six; it is divisible by six and has absolute value at most five.  The
zero-sum congruence then kills the second coordinate.  The translation kernel
inside (4.6) is generated by $(6,-1)$.

\begin{lemma}[Sifted two-sum lemma]\label{lem:sumset}
$T_m+T_m=C_m$.
\end{lemma}

\begin{proof}
For prescribed $y\in C_m$, choose $a$ prime by prime so that both $a$ and
$y-a$ lie in $T_m$.  A prime restricting these conditions divides neither
six nor the relevant coefficient, so it is at least five; at most two residue
classes are forbidden.  Primes dividing six impose no restriction.  Lifting
through prime powers and applying CRT gives the required $a$.
\end{proof}

Prime by prime, the two excluded classes are explicitly $-6^{-1}$ and
$y+6^{-1}$ modulo a prime $\ell\nmid6$; they may coincide, but there are never
more than two.  Since then $\ell\ge5$, a class remains.  If $\ell=2$ or $3$,
$1+6a$ is automatically a unit modulo $\ell$, even when $\ell$ divides $m$.

Choose three pairs in $T_m$ with sums $-1,0,0$.  The corresponding six
positive units sum to $6+6(-1)=0$ modulo $6m$, and their row maps to $(6,-1)$.
Thus degree six kills the last kernel generator.

Every row of length at most five killed the entire presentation in (4.6),
whereas $(6,-1)$ is nonzero there.  The constructed sixth-order row is
therefore a generator of the complete translation kernel, not merely an
arbitrary relation appearing at degree six.  This supplies both the strict
lower bound and the closing upper bound.

\begin{corollary}\label{cor:unit-close}
If $6\mid n$, then $\calL_{\le6}(\units n)=K(\units n)$, while the free
summand in (4.5) proves nonclosure through degree five.
\end{corollary}

Proposition~\ref{prop:unit-lattice} and
Corollary~\ref{cor:unit-close} prove the lattice part of
Theorem~\ref{thm:unit-main}.  The global order-six reconstruction theorem of
Gr\"unbaum--Moore \cite{GrunbaumMoore1995} is compatible with this bound;
the explicit support quotient and its closing row are the calculations above.

\section{Rational signals on the exact unit support}\label{sec:signals}

We now add the Galois condition that is absent from the integral calculation.
If $3\nmid n$, Proposition~\ref{prop:unit-lattice} says
$\calL_{\le4}(\units n)=K(\units n)$.  The phase-ratio bridge then shows that
every surviving ratio is a translation, proving part (2) of
Theorem~\ref{thm:unit-main}.

Let $n=6m$.  Proposition~\ref{prop:unit-lattice} gives
$\calL_{\le5}(\units{6m})=\calL_{\le4}(\units{6m})$.  Hence the phase-ratio
bridge identifies the fourth- and fifth-order invisible ratios with the same
character group.  In the coordinates of (4.6), such a character has
\[
 r(v_t)=ab^t,\qquad r(-v_t)=a^{-1}b^{-t},\qquad b\in\mu_m.    \tag{5.1}
\]
Indeed, a character of $\Z\oplus C_m$ is freely specified by the image $a$ of
$(1,0)$ and by the image $b$ of $(0,1)$, with the sole condition $b^m=1$.
The negative formula follows from the inverse-pair row, not from an additional
reality assumption.  Thus (5.1) is the complete complex ambiguity before
translations and Galois descent.

A translation by $y$ multiplies $(a,b)$ by
$(\zeta_n^y,\zeta_m^y)$.  Choose $y$ modulo $m$ to make $b=1$.  Define
\[
 \eps(u)=\begin{cases}1,&u\equiv1\pmod6,\\-1,&u\equiv-1\pmod6.
 \end{cases}
\]
The normalized ratio is then
\[
 r_u=z^{\eps(u)}.                                            \tag{5.2}
\]

\begin{theorem}[Exact-unit rational descent]\label{thm:unit-descent}
Let $f,g:C_{6m}\to\Q$ have exact Fourier support $\units{6m}$ and equal
autocorrelations through order four.  After translating $g$, there are
$\alpha\in\Q(\zeta_{6m})^\times$ and $z\in\Q(\zeta_6)^\times$ such that
\[
 \widehat f(u)=\sigma_u(\alpha),\qquad
 \widehat g(u)=\sigma_u(z\alpha),\qquad z\overline z=1.     \tag{5.3}
\]
Conversely every such pair, extended by zero off the unit support, is
rational-valued and agrees through order five, hence also through order four.
Two normalized parameters are
translation-equivalent exactly modulo $\mu_6$, and order six agrees exactly
when $z^6=1$.
\end{theorem}

\begin{proof}
Rationality gives Galois covariance (3.3).  Applying it to the ratio at
$u=1$ yields
\[
 \sigma_a(z)=z^{\eps(a)}\qquad(a\in\units{6m}).              \tag{5.4}
\]
The kernel of $\eps:\units{6m}\to\{\pm1\}$ has index two and fixes
$\zeta_6$.  Its fixed field is therefore precisely $\Q(\zeta_6)$, so
$z\in\Q(\zeta_6)^\times$.  Complex conjugation corresponds to $a=-1$, and
(5.4) gives $\overline z=z^{-1}$.

To justify the fixed field statement without a degree shortcut, restriction
of automorphisms gives the surjection
\[
 \Gal(\Q(\zeta_{6m})/\Q)\longrightarrow
 \Gal(\Q(\zeta_6)/\Q)\cong\{\pm1\}.
\]
It is exactly $a\mapsto\eps(a)$.  Hence its kernel has fixed field
$\Q(\zeta_6)$.  Equation (5.4) says that every element of this kernel fixes
$z$, while the nontrivial coset sends it to its conjugate.

Put $\alpha=\widehat f(1)$.  Galois covariance gives the first equation in
(5.3), and (5.2)--(5.4) give the second.  Conversely, for arbitrary nonzero
$\alpha$ and norm-one $z$, the right side of (5.3) is Galois equivariant and
therefore defines rational signals with exact support $\units{6m}$.  Every
zero-sum row of length at most five has zero $\eps$-sum by the argument around
(4.6), so its ratio product is one.  Proposition~\ref{prop:ratio} proves
equality of the autocorrelations.

The exact-support assertion in the converse is immediate but worth recording:
every conjugate $\sigma_u(\alpha)$ and $\sigma_u(z\alpha)$ is nonzero, while
we set all nonunit coefficients to zero.  Galois equivariance preserves this
zero pattern.  Formula (3.4) then gives rational time-domain values, and the
automorphism $u=-1$ gives the conjugate symmetry needed for reality.

Translations preserving the normalization $b=1$ have $m\mid y$, and
$\zeta_{6m}^y$ then runs through $\mu_6$.  Every degree-six row has
$\eps$-sum $0$ or $\pm6$, while the closing row constructed after
Lemma~\ref{lem:sumset} has sum six.  Hence the sixth-order data read exactly
$z^6$.  They agree precisely for $z\in\mu_6$, which is exactly the residual
translation case.
\end{proof}

The norm-one parameter is a one-dimensional rational torus.  Since
$\Q(\zeta_6)=\Q(\sqrt{-3})$, every parameter other than $-1$ can be written
\[
 z=\frac{a+b\sqrt{-3}}{a-b\sqrt{-3}}qquad(a,b\in\Q),        \tag{5.5}
\]
with $-1$ obtained by $a=0$.  This parametrization is optional for the proof,
but it makes clear that the common fourth- and fifth-order ambiguity is
generally infinite even though the residual translation subgroup $\mu_6$ is
finite.  The sixth-order
test collapses the torus exactly to those six translation points.

This proves all signal-level assertions in Theorem~\ref{thm:unit-main}.  The
exact-support hypothesis is essential: it licenses every Fourier division in
Proposition~\ref{prop:ratio} and in (5.1).

\subsection{The \texorpdfstring{$C_{30}$}{C30} question}

At $n=30$, Theorem~\ref{thm:unit-descent} gives the order-four and order-five
classification stated in
Corollary~\ref{cor:u30-intro}.  The displayed construction of
Agulnick--Busick-Warner \cite{AgulnickBusickWarner2026} uses a common
amplitude in a quadratic subfield.  The complete classification permits
$\alpha$ to range over all of $\Q(\zeta_{30})^\times$, while the relative
phase remains in the same norm-one torus in $\Q(\zeta_6)$.  Thus the larger
field enlarges the common amplitude, not the ambiguity mechanism.  This is an
answer to that support-specific question, not a priority assertion.

For example, choose any primitive $\alpha\in\Q(\zeta_{30})^\times$ and any
rational point (5.5) with $z^6\ne1$.  The inverse transforms supplied by
(5.3) form a rational pair agreeing through order five, and therefore through
order four, but not order six.
Changing $\alpha$ changes both signals simultaneously and does not change
their ratio.  Changing $z$ moves along the actual ambiguity family.  This
separates the common-amplitude degree of freedom from the relative phase in a
way that is invisible if one works only with a single displayed example.

\begin{proofboundary}
Theorem~\ref{thm:unit-descent} classifies rational signal pairs only on the
exact unit support.  Later sections use the same lattice formalism on all 255
stable supports, but do not claim that every integral obstruction there has a
rational signal realization.
\end{proofboundary}

\section{Local CRT box presentations for
\texorpdfstring{$C_{2pq}$}{C2pq}}\label{sec:boxes}

Fix distinct odd primes $p<q$ and identify
$C_{2pq}=C_2\times C_p\times C_q$.  In the fixed order
\[
 (E,P,Q,P1,Q1,F,G)
 =\bigl(\Orb2,\Orb p,\Orb q,\Orb{2p},\Orb{2q},\Orb{pq},
        \Orb{2pq}\bigr),                                    \tag{6.1}
\]
these are the seven nonzero automorphism orbits.  The orbit $\Orb1=\{0\}$
will be added only after the seven-box classification.

The name ``box'' records the nonzero CRT coordinates.  With
$a\in C_p^\times$ and $b\in C_q^\times$, the complete list is
\[
\begin{array}{c|c|c|c}
\text{box}&\text{points}&\text{order}&\text{cardinality}\\
\midrule
E&(1,0,0)&2&1\\
P&(0,a,0)&p&p-1\\
Q&(0,0,b)&q&q-1\\
P1&(1,a,0)&2p&p-1\\
Q1&(1,0,b)&2q&q-1\\
F&(0,a,b)&pq&(p-1)(q-1)\\
G&(1,a,b)&2pq&(p-1)(q-1).
\end{array}                                                   \tag{6.1a}
\]
Thus a stable support is a choice of boxes and possibly $\Orb1$.  There are
$2^7-1=127$ nonempty base masks and $2(127)+1=255$ nonempty stable supports.

The quotient $A_d(B)$ is universal for functional equations: a map
$h:B\to H$ into any abelian group kills every zero-sum row of length at most
$d$ exactly when it factors through $A_d(B)$.  The proof below solves these
equations and then uses coordinate characters to show that the resulting
parameters are independent.  This identifies the quotient, not merely an
upper bound on it.

For a single box $B$, the cumulative quotients through degree four are as
follows; ``same'' repeats the preceding entry, and the $p=3$ rows have
$q\ge5$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lccc@{}}
\toprule
$B$ & $A_2(B)$ & $A_3(B)$ & $A_4(B)$\\
\midrule
$E$ & $C_2$ & $C_2$ & $C_2$\\
$P$ & $\Z^{(p-1)/2}$ & $C_p$ & $C_p$\\
$Q$ & $\Z^{(q-1)/2}$ & $C_q$ & $C_q$\\
$P1$, $p=3$ & $\Z$ & $\Z$ & $\Z$\\
$P1$, $p\ge5$ & $\Z^{(p-1)/2}$ & same & $C_{2p}$\\
$Q1$ & $\Z^{(q-1)/2}$ & same & $C_{2q}$\\
$F$ & $\Z^{(p-1)(q-1)/2}$ & $C_p\oplus C_q$ & same\\
$G$, $p=3$ & $\Z^{q-1}$ & same & $\Z\oplus C_q$\\
$G$, $p\ge5$ & $\Z^{(p-1)(q-1)/2}$ & same
    & $C_2\oplus C_p\oplus C_q$\\
\bottomrule
\end{tabular}
\caption{Cumulative local box presentations.}\label{tab:local}
\end{table}

Equivalently, at degree four a homomorphism from a selected box quotient to
an arbitrary abelian target has the universal normal forms
\[
\begin{array}{c|l}
E&c,\ 2c=0,\\
P&au,\ pu=0,\\
Q&bv,\ qv=0,\\
P1\ (p\ge5)&c+au,\ 2c=pu=0,\\
P1\ (p=3)&au,\ u\text{ free},\\
Q1&c+bv,\ 2c=qv=0,\\
F&au+bv,\ pu=qv=0,\\
G\ (p\ge5)&c+au+bv,\ 2c=pu=qv=0,\\
G\ (p=3)&au+bv,\ u\text{ free},\ qv=0.
\end{array}                                                   \tag{6.2}
\]

\begin{proposition}[Local box theorem]\label{prop:local-boxes}
Table~\ref{tab:local} and the normal forms in (6.2) hold uniformly for all
admissible $p,q$.
\end{proposition}

\begin{proof}
Every nontrivial box is stable under negation without fixed points.  Pair
rows identify opposite generators and give the free ranks in the $A_2$
column; on $E$, the row $2e_E$ gives $C_2$.

On a parity-zero punctured prime line, pairs and triples give partial
additivity $f(x+y)=f(x)+f(y)$ whenever the three terms are nonzero.  Moving
along the punctured line yields $f(x)=xu$, and the full prime cycle gives
$ru=0$.  This proves the $P,Q$ rows.

To see the punctured-line step explicitly, fix $x\ne0$.  Partial additivity
gives $f(kx)=kf(x)$ until the additive cycle returns to zero; the final step
gives $rf(x)=0$.  Every nonzero point is a multiple of $x$, so with
$u=x^{-1}f(x)$ one obtains $f(a)=au$.  Conversely this formula kills every
zero-sum row, proving that the $C_r$ factor is exact.

On a parity-one punctured line there are no odd rows.  For $r\ge5$, the
quadruples $(x,1,1,-x-2)$ give $f(x+2)=f(x)+2f(1)$.  Removing zero from the
translation-by-two cycle leaves a connected path, so $f(x)=c+xu$.
An opposite pair gives $2c=0$.  For $r\ge7$, the valid row
$(2,2,2,r-6)$ gives $4c+ru=0$, hence $ru=0$.  At the endpoint $r=5$, the
separate zero-sum row $(1,1,1,2)$ gives $4c+5u=0$, hence $5u=0$.
The coordinate characters realize both factors.  For $r=3$, every
quadruple contains two signs of each kind and gives nothing beyond the pair
relation, leaving one free generator.  This proves both $P1$ branches and the
always-generic $Q1$ row, including the endpoint $q=5$.

The exception at three is structural.  When $r\ge5$, deleting zero from the
translation-by-two cycle leaves enough overlapping edges to compare all
values.  For $r=3$, the two remaining vertices are opposites and every even
zero-sum relation uses the two signs equally.  The generic $C_2$ constant and
$C_3$ slope therefore merge into one unrestricted integral sign parameter.

For $F$ with $p,q\ge5$, fix a horizontal displacement $s$ and compare
\[
 (x+s,y)+(c,d)=(x,y)+(c+s,d).                               \tag{6.3}
\]
An auxiliary $(c,d)$ can avoid at most four $p$-classes and three
$q$-classes; at $p=5$ the endpoint is handled by using the already fixed
nonzero endpoints before choosing the auxiliary class.  Thus horizontal
differences are independent of the base point.  A second comparison makes
them additive, and the vertical argument is identical.  Hence
$f(a,b)=c+au+bv$ with $pu=qv=0$.  Pairs give $2c=0$ and a valid triple gives
$3c=0$, so $c=0$.

When $p=3$, write $h(b)=f(1,b)$ and recover the negative sheet by pairs.
Same-sheet triples make pair sums with a fixed nonzero total have the same
$h$-value.  A bridge point avoiding at most four $q$-classes covers zero
totals, already for $q=5$.  The difference equation gives
$h(b)=u+bv$, $3u=0$, $qv=0$.  Therefore $A_3(F)=C_3\oplus C_q$.

For $G$ with $p,q\ge5$, a zero-sum quadruple made from two opposite-sheet
pairs makes every horizontal and vertical difference base-point independent.
The same avoidance argument gives $f(a,b)=c+au+bv$.  Pairs impose $2c=0$,
and the three coordinate characters prove independence of the
$C_2,C_p,C_q$ factors.

Finally let $p=3$.  Again write $h(b)=f(1,b)$.  Every zero-sum quadruple has
two signs of each kind and is a Freiman relation on $C_q^\times$.  Its
universal solutions are $h(b)=u+bv$ with $u$ free and $qv=0$.  This gives
$A_4(G)=\Z\oplus C_q$ and completes the table.
\end{proof}

The avoidance arguments are uniform at the small endpoints.  The two points
being compared are fixed before the auxiliary point is selected.  At most
four $p$-classes and three $q$-classes are then unavailable.  At $p=5$ the
explicit endpoint relations leave the fifth class; no asymptotic density
estimate or division by $p-3$ is used.  The separate two-sheet proof handles
$p=3$, precisely where the generic auxiliary point need not exist.

Finally, the three CRT coordinate characters restrict to the parity constant,
the $p$-slope, and the $q$-slope in (6.2).  They certify independence of the
three primary factors in every generic row.  In the exceptional $P1,G$ rows,
the integral sign map has infinite image and proves that no local row through
degree four can kill the free generator.

The free sign in the last row is the unique local mechanism capable of
surviving through degree five.  It is the local form of the exceptional unit
support in Section~\ref{sec:units}.

\begin{corollary}[Compatibility on the unit box]\label{cor:unit-compat}
For $G=\Orb{2pq}=\units{2pq}$,
\[
 \depth(G)=6\quad(p=3),\qquad \depth(G)=4\quad(p,q\ge5).
\]
\end{corollary}

\begin{proof}
If $p=3$, the local form is $\Z\oplus C_q$; the critical-family argument in
Section~\ref{sec:profiles} shows exact depth six.  Independently,
Proposition~\ref{prop:unit-lattice} and Corollary~\ref{cor:unit-close} give
the same conclusion for $n=6q$.  If $p,q\ge5$, (6.2) is the ambient CRT
character group and degree three has not yet imposed the generic quartic
relations, so the exact depth is four; this also follows from
$3\nmid2pq$ in Proposition~\ref{prop:unit-lattice}.
\end{proof}

\section{The Cubic Skeleton}\label{sec:cubic}

Represent a nonempty union of the seven boxes (6.1) by its Boolean mask in
the order $(E,P,Q,P1,Q1,F,G)$.  The mask $E$ is already closed at degree two.
For every other mask, the following formula characterizes cubic closure:

A homomorphism $A_3(S)\to H$ is a function on $S$ annihilating every
zero-sum multiset of length at most three.  Closure means that each such
function is the restriction of one character of the generated CRT subgroup.
Writing its coordinates as $(\eta,\alpha,\beta)$, a character has
\[
 2\eta=0,\qquad p\alpha=0,\qquad q\beta=0,                  \tag{7.0}
\]
and the seven restrictions
\[
\begin{array}{c|c@{\qquad}c|c}
E&\eta&P[a]&a\alpha\\
Q[b]&b\beta&P1[a]&\eta+a\alpha\\
Q1[b]&\eta+b\beta&F[a,b]&a\alpha+b\beta\\
G[a,b]&\eta+a\alpha+b\beta&&
\end{array}
\]
The local cubic equations already force the displayed linear forms on
$P,Q,F$.  Initially the parity-one boxes may carry arbitrary odd functions
$x(a),y(b),z(a,b)$.  The problem is exactly to decide which selected-box
patterns force these odd functions into the common character form (7.0).
\begin{equation}
\begin{aligned}
T_3={}&(F\land G)
\lor(P\land P1\land F)
\lor(Q\land Q1\land F)\\
&\lor(E\land P\land Q\land P1)
\lor(E\land P\land Q\land Q1)\\
&\lor(P\land\neg Q1\land\neg G)
\lor(Q\land\neg P1\land\neg G)\\
&\lor(F\land\neg P1\land\neg Q1)
\lor(P\land Q\land G\land\neg E)\\
&\lor(P1\land Q1\land F\land\neg E).
\end{aligned}
\tag{7.1}
\end{equation}

\begin{theorem}[Cubic iff theorem]\label{thm:cubic}
A nonempty seven-box mask other than $E$ closes at degree three if and only if
it satisfies (7.1).  Exactly 77 masks do so, and all have first closing degree
three.
\end{theorem}

\subsection{Exhaustive triple types}

A zero-sum triple contains zero or two parity-one points.  Coordinate
feasibility gives exactly the following nineteen box-count patterns:
\[
\begin{gathered}
 PPP,\ QQQ,\ FFF,\ PFF,\ QFF,\ PQF,\ FGG,\ Q1FG,\ P1FG,\\
 P1Q1F,\ QGG,\ QQ1Q1,\ QP1G,\ PGG,\ PQ1G,\ PP1P1,\\
 EFG,\ EQQ1,\ EPP1.
\end{gathered}                                                \tag{7.2}
\]
Up to exchanging $p$ and $q$, every mixed equation is consequently of one
of the ten forms
\begin{equation}
\begin{aligned}
&P+2P1,\quad P+2F,\quad P+Q+F,\quad P+2G,\quad F+2G,\\
&E+P+P1,\quad E+F+G,\quad Q+P1+G,\quad P1+F+G,
  \quad P1+Q1+F.
\end{aligned}
\tag{7.3}
\end{equation}
There is no parity-compatible twentieth pattern.

Here is the coordinate check behind exhaustiveness.  The parity coordinate of
a triple is zero only when it contains zero or two points from
$P1,Q1,G$.  With no parity-one point, each prime coordinate must either occur
three times in one active box or be shared among $P,Q,F$, giving the first six
patterns in (7.2).  With two parity-one points, their nonzero prime
coordinates determine which parity-zero box can cancel them.  If the two
points lie in the same box this gives $FGG,QGG,PGG,QQ1Q1,PP1P1$ and their
mixed-axis versions; if they lie in different boxes it gives the remaining
attachments $Q1FG,P1FG,P1Q1F,QP1G,PQ1G,EFG,EQQ1,EPP1$.
Every case is realized by nonzero coordinates.  Three parity-one points are
impossible before the prime coordinates are considered.

\subsection{Sufficiency}

We use five propagation facts, all valid with values in an arbitrary abelian
group.

\begin{lemma}[Cubic propagation]\label{lem:cubic-propagation}
The equations in (7.3) have the following consequences.
\begin{enumerate}
\item If $P,P1$ occur, the relation $P+2P1$ forces
$x(a)=\eta+a\alpha$ with $2\eta=0$.  The exchanged assertion holds.
\item $P+2F$ identifies the $P$ and $F$ $p$-slopes; the exchanged and
two-axis versions identify the corresponding slopes.
\item If $P,G$ occur, then $z(a,b)=a\alpha+v(b)$ with $v$ odd.  If $Q,G$
also occur, then $z(a,b)=\eta+a\alpha+b\beta$, $2\eta=0$.
\item If $F,G$ occur, then $z(a,b)=\eta+a\phi+b\psi$ with $2\eta=0$.
\item The rows $E+P+P1,E+Q+Q1,E+F+G$ identify the parity constant
with $E$.  The rows $Q+P1+G$ and $P+Q1+G$ give, respectively,
$z(a,b)=x(a)+b\beta$ and $z(a,b)=a\alpha+y(b)$.  Once
$x(a)=\eta+a\phi$, the row $P1+F+G$ gives
$z(a,b)=\eta+a\phi+b\psi$, and similarly after exchanging the primes.
Finally $P1+Q1+F$ forces
$x(a)-a\phi=-(y(b)-b\psi)=\eta$ with $2\eta=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), $P+2P1$ gives
$x(a)+x(c)=(a+c)\alpha$.  If $h(a)=x(a)-a\alpha$, taking $c=a$ gives
$2h(a)=0$, while varying $c$ makes $h$ constant.  This includes $p=3$.

For (2), $P+2F$ gives $2a(\phi-\alpha)=0$.  The difference is $p$-torsion
and $p$ is odd, hence $\phi=\alpha$.  The other cases are identical.

For (3), fixing one coordinate in $P+2G$ and subtracting two instances makes
the $p$-difference independent of the $q$-base point, producing
$a\alpha+v(b)$; opposite pairs make $v$ odd.  At $p=3$ the two apparent
sheets are identified by that simultaneous oddness.  Applying the exchanged
equation and comparing the two forms gives the affine expression and the
two-torsion constant.

For (4), subtract the $F$ slopes and set
$h(a,b)=z(a,b)-a\phi-b\psi$.  Relations $F+2G$ make $h$ constant on the
punctured-rectangle adjacency graph and pairs impose $2h=0$.  The graph is
connected for $p\ge5$.  For $p=3$, simultaneous oddness reduces opposite
first coordinates and a third nonzero $q$-coordinate completes the
comparison.

For (5), the three rows containing $E$ compare its value directly with the
constant term of the other parity-one box.  Substitution in $Q+P1+G$ and
$P+Q1+G$ gives the two displayed attachment formulas.  Substitution in
$P1+F+G$ gives the affine form on $G$.  In $P1+Q1+F$, separating the $p$
and $q$ variables makes $x(a)-a\phi$ and $-(y(b)-b\psi)$ one constant;
inverse pairs make it two-torsion.
\end{proof}

For each of the ten clauses in (7.1), Appendix~\ref{app:boolean} gives one
uniform routing scheme with five explicit fields: the optional selected box,
the mixed row used, the part of Lemma~\ref{lem:cubic-propagation} applied, and
the resulting normal form.  The table includes the cases in which no mixed
row is needed because a selected primary coordinate or the sole parity box is
an independent character factor.  Thus every bit not fixed by a clause is
accounted for.  Reading any row of that matrix shows that every selected box
carries the restriction of one common character
$(\eta,\alpha,\beta)$; hence the obstruction quotient vanishes.  This proves
the forward implication of Theorem~\ref{thm:cubic} without a finite mask
enumeration.

\subsection{Necessity}

The Boolean complement of (7.1), together with the special mask $E$, is the
union of the ten terms
\[
\begin{array}{ll}
N_1=G\neg F\neg P,&N_2=G\neg F\neg Q,\\
N_3=P1\neg F\neg P,&N_4=Q1\neg F\neg Q,\\
N_5=P1\neg G\neg P\neg Q1,&N_6=Q1\neg G\neg P1\neg Q,\\
N_7=\neg E\neg F\neg P\neg Q,&
N_8=EG\neg F\neg P1\neg Q1,\\
N_9=EQ1\neg G\neg P\neg Q,&
N_{10}=P1Q1\neg E\neg F\neg G.
\end{array}                                                   \tag{7.4}
\]
Conjunction signs are suppressed only in this display.

For $N_1,N_3$, take a nonzero odd function
$\sigma_p:C_p^\times\to\Z$ on the selected $P1$ and $G$ boxes.  Every
available dangerous triple either needs the missing $F$ or $P$, or pairs
opposite $p$-arguments; the function therefore kills every cubic row.
$N_2,N_4$ use the exchanged witness.  For $N_5,N_6$, use an odd function on
the single surviving parity-one axis.  For $N_7$, use any nonzero odd
function on a selected box among $P1,Q1,G$: three parity-one points cannot be
zero-sum.  For $N_8,N_9$, take target $C_2$, value one on $E$, and zero
elsewhere.  For $N_{10}$, take target $C_2$, value one on $P1$, and zero
elsewhere.  The missing-box hypotheses prevent every one-point attachment,
while two occurrences cancel in $C_2$.

One may choose the integer witness concretely: select a representative pair
$\{a,-a\}$, put $\sigma_p(a)=1$, $\sigma_p(-a)=-1$, and set all other values
to zero.  For $N_1,N_3$, the only surviving triple equations involving its
support pair opposite $p$-arguments, so the two values cancel.  Because the
generated CRT subgroup is finite, every homomorphism from it to $\Z$ is zero;
the nonzero witness cannot be an ambient character.  This avoids any appeal to
dimension counting.

For the $C_2$ witnesses, an ambient parity character gives the same value on
every selected parity-one box.  The $N_8,N_9,N_{10}$ assignments deliberately
give different values to two selected parity-one boxes, while the absent boxes
remove every cubic relation that would compare them.  Hence these witnesses
are also noncharacters for a structural reason, not merely because a finite
matrix has positive nullity.

The integer-valued witnesses cannot be characters of a finite group, and the
$C_2$ witnesses disagree with the unique ambient parity character on the
selected boxes.  Each is therefore a genuine cubic defect.  Appendix
\ref{app:boolean} expands the coverage table, proving the reverse implication
without a machine-generated Boolean premise.

Finally, degree two contains only inverse-pair rows inside each box.
Table~\ref{tab:local} shows that $E$ is the only nonempty base mask already
closed at two.  Direct Boolean reduction of the ten disjointly audited
clauses gives 77 positive masks; Appendix~\ref{app:boolean} includes an
elementary count.  Thus all 77 close first at three.

Adjoining the optional zero orbit doubles them, so 154 of the 255 supports
have depth three.

\section{The Quartic Skeleton}\label{sec:quartic}

We next work modulo the local degree-four forms (6.2).  Fourteen uniform
zero-sum connector types, listed in Appendix~\ref{app:connectors}, attach the
remaining local parameters.  The specialization
\[
 P1[a]+G[-a,b]+G[c,d]+G[-c,-b-d]=0                          \tag{8.1}
\]
and its $p\leftrightarrow q$ exchange are load-bearing.  This is the second
parameter choice of type X10, not a fifteenth connector: it supplies both the
slope edge and the parity/sign edge.

The connector types perform three overlapping jobs:
\[
\begin{array}{c|l}
\text{job}&\text{types}\\
\midrule
\text{axis-to-rectangle slope attachment}&X2,X3,X6\\
\text{rectangle and cross-box comparison}&X1,X4,X7,X9,X10B,X13,X14\\
\text{parity anchoring}&X5,X8,X10A,X10B,X11,X12.
\end{array}                                                   \tag{8.0}
\]
Some types necessarily occur in two rows.  In particular, merging X10A and
X10B merely because they have the same box counts would erase (8.1).
Appendix~\ref{app:connectors} supplies uniform nonvanishing parameter choices,
including the $p=3,q=5$ endpoints.

We repeatedly use the following elementary isolation principle.  If a
connector image is $r+bs$, where $s$ has odd prime order, two admissible
values of $b$ whose difference is a unit isolate $s$ and then $r$.  A
difference $2s$ also suffices by Bezout.  Thus primary components can be
separated symbolically, without sampling the primes.

\begin{lemma}[Primary isolation]\label{lem:isolation}
Let $s$ have order dividing an odd prime $r$.  If $x+b_1s=0$ and
$x+b_2s=0$, with $b_1-b_2$ a unit modulo $r$, then $s=x=0$.  The conclusion
also holds when $b_1-b_2=2$.
\end{lemma}

\begin{proof}
Subtraction gives $(b_1-b_2)s=0$.  Multiplication by a unit is an
automorphism of the $r$-primary group, so $s=0$ and substitution gives $x=0$.
Two is a unit because $r$ is odd.  The argument may be applied after primary
projection and therefore does not assume that a splitting was already chosen.
\end{proof}

\begin{theorem}[Quartic closure theorem]\label{thm:quartic}
Among the masks not closed by degree three, the exact degree-four failure sets
are
\[
\begin{array}{ll}
p,q\ge5:&0x18,\ 0x1a,\ 0x1c,\\
p=3:&0x08,\ 0x0c,\ 0x18,\ 0x1a,\ 0x1c,\
       0x40,\ 0x44,\ 0x48,\ 0x4c.
\end{array}                                                   \tag{8.2}
\]
Consequently 46 generic and 40 prime-three residual masks close first at
degree four.
\end{theorem}

\subsection{Generic branch}

Suppose $p,q\ge5$.  All local parameters split into their $2$-, $p$-, and
$q$-primary layers.  On the $p$-layer, the vertices $P,P1,F,G$ have the six
edges
\[
\begin{array}{lll}
P-P1:\mathrm{X2},&P-F:\mathrm{X6},&P-G:\mathrm{X3},\\
P1-F:\mathrm{X13},&P1-G:\mathrm{X10B},&F-G:\mathrm{X1}.
\end{array}                                                   \tag{8.3}
\]
This is a complete graph.  The exchanged connectors give the complete graph
on $Q,Q1,F,G$ for the $q$-layer.  Therefore each selected prime layer has
exactly one ambient coordinate.

An edge in (8.3) means equality of the named local slope parameters.  X1, for
example, gives twice the $F-G$ difference; Lemma~\ref{lem:isolation} removes
the factor two.  X10B gives the $P1-G$ difference, while X10A by itself only
anchors a parity combination.  Since the graph is complete, every nonempty
induced subgraph is connected, including supports containing only two of the
four slope vertices.

The parity vertices are $E,P1,Q1,G$.  Edges from $E$ to the other three and
from each odd line to $G$ are available whenever their endpoint boxes occur.
The remaining edge $P1-Q1$ comes from X7 if $F$ occurs, or from X14 if both
$P,Q$ occur.  Disconnection is possible only if $P1,Q1$ occur,
$E,G,F$ do not, and $P,Q$ are not both present.  In the bit order (6.1) these
are exactly $0x18,0x1a,0x1c$.  This proves the first line of (8.2).

These masks decode to $P1\cup Q1$, $P\cup P1\cup Q1$, and
$Q\cup P1\cup Q1$.  The graph already identifies the surviving class as a
diagonal parity discrepancy: it is the generic depth-six obstruction on the
first mask and the depth-five obstruction on the latter two.

\subsection{The prime-three branch}

Let $p=3$.  The $C_q$ vertices still form a complete graph.  The parity/three
part has six generators
\[
 (e,p,u,c,f,g)=(E,P,P1,Q1,F,G),
\]
with $2e=3p=2c=3f=0$ and $u,g$ free.  Their common images in $C_6$ are
$(3,4,1,3,4,1)$.  The connector types yield the following twelve rows:
\[
\begin{array}{c|c}
FG:f+2g & PP1:p+2u\\
PG:p+2g & PF:p+2f\\
P1F:2u-2f & P1G:u-g\\
EG:e+3g & EP1:e+3u\\
EQ1:e+c & Q1G:c+3g\\
P1Q1F:u+c-f & PP1Q1:p-u+c.
\end{array}                                                   \tag{8.4}
\]
Every row maps to zero in $C_6$, and the isolation principle separates an
attached $C_q$ component.

The target map is
\[
 e,p,u,c,f,g\longmapsto3,4,1,3,4,1\quad\text{in }C_6.        \tag{8.5}
\]
Each row of (8.4) visibly lies in its kernel.  The free elements $u,g$ are
integral lifts of a sign coordinate.  An anchor turns such a lift into one
element of order six; it is not legitimate to split it in advance as an
independent $C_2$ constant and $C_3$ slope.  The integral presentation is
exactly what keeps that distinction visible.

If neither free generator occurs, ordinary connectors give the ambient
target.  If $g$ occurs without $u$, one of $E,P,F,Q1$ anchors it to order six;
without an anchor the failures are $0x40,0x44$.  If both occur, (8.1) gives
$u=g$, and the same anchors close the common generator; the failures are
$0x48,0x4c$.  If $u$ occurs without $g$, one of $E,P,F$ anchors it.  Without
an anchor the failures are $0x08,0x0c,0x18,0x1c$.  When anchored, $Q1$ is
attached by the exchanged X12, X7, or X14 except for $0x1a$, where an extra
$C_2$ survives.  These are precisely the nine failures in (8.2).

The division is exhaustive because $u,g$ are the only free generators.  If
both are absent, all remaining generators have order two or three and the
ordinary connectors identify them with (8.5).  If exactly one is present,
the listed anchor set contains every row in (8.4) with a nonzero coefficient
on it.  If both occur, X10B first reduces them to one common generator and the
same anchor analysis applies.  The exceptional $Q1$ attachment on $0x1a$
leaves exactly the diagonal $C_2$ killed by the fifth-order bridge.

Theorem~\ref{thm:cubic} accounts for 77 masks.  Removing those, $E$, and the
failure sets from the 127 base masks leaves 46 generic and 40 prime-three
masks.  The local forms show they were not closed earlier, so their first
closing degree is four.  This proves Theorem~\ref{thm:quartic}.

\begin{remark}
The hexadecimal masks are only compact names.  Appendix~\ref{app:boolean}
decodes the bit order and lists the routed families.  The proof above is
uniform in $p,q$ and uses no sampled Smith normal form.
\end{remark}

The finite atlases at $n=30,42,70,110$ were used for discovery and regression
only.  The proof of Theorem~\ref{thm:quartic} consists of the parameterized
rows in Appendix~\ref{app:connectors}, Lemma~\ref{lem:isolation}, the complete
primary graphs, and the fixed integral presentation (8.4).  None of those
steps interpolates from a numerical prime sample.

\section{Depth five, depth six, and the complete profiles}\label{sec:profiles}

The failures in (8.2) split into two depth-five bridges and the critical
depth-six bases.

For each family we prove exactness in two steps.  First we exhibit a bounded
quotient with a nonzero restriction to the translation kernel, proving
failure at the preceding degree.  Then we write a zero-sum row representing a
generator of that kernel.  A late relation alone would give only an upper
bound; a defect alone would give only a lower bound.

\begin{proposition}[Generic critical pair]\label{prop:generic-critical}
If $p,q\ge5$, the support $P1\cup Q1$ has
\[
 K(P1\cup Q1)/\calL_{\le5}(P1\cup Q1)\cong C_2              \tag{9.1}
\]
and closes at degree six.
\end{proposition}

\begin{proof}
The internal presentations are $C_{2p}$ and $C_{2q}$.  A mixed relation of
length at most four must split two-plus-two between the boxes, and each pair
is opposite.  Odd rows do not exist, so through degree five
$A_5(P1\cup Q1)=C_{2p}\oplus C_{2q}$.  The map to the generated CRT subgroup
identifies the two parity coordinates, and its kernel is their diagonal
element, proving (9.1).

If $x,y$ generate $C_{2p},C_{2q}$, the map to the CRT target sends their
parity components to the same element of $C_2$ and their odd-primary
components to independent coordinates.  The kernel is generated by $px-qy$,
an element of order two.  Every mixed four-term row is already an opposite
pair in each box, and every odd row is forbidden by parity, so no relation
through degree five changes that class.

Choose a coordinate-zero triple $(1,1,-2)$ in each odd line.  Each triple has
odd parity, while their union is a genuine length-six zero-sum row.  It
represents the diagonal element, so degree six closes the support.
\end{proof}

This support is the sharpness family appearing in Casper--Orozco
\cite{CasperOrozco2026}; the exact quotient and its placement in the full
profile are the assertions used here.

\begin{proposition}[Prime-three critical family]\label{prop:three-critical}
Let $p=3$.  The seven bases
\[
 P1,\quad Q\cup P1,\quad P1\cup Q1,\quad G,\quad Q\cup G,
 \quad P1\cup G,\quad Q\cup P1\cup G                         \tag{9.2}
\]
have fifth-order obstruction $\Z$ and close at degree six.
\end{proposition}

\begin{proof}
Put $A=P1=\Orb6$, $B=Q1=\Orb{2q}$, $C=Q=\Orb q$, and
$D=G=\Orb{6q}$.  Let $\eta$ be the $C_3$ sign on $A,D$ and zero on $B,C$.
On each support in
\[
 A,\ A\cup C,\ A\cup B,\ D,\ C\cup D,\ A\cup D,
 A\cup C\cup D,                                             \tag{9.3}
\]
every zero-sum row of length at most five has $\eta=0$.  Its sign sum is
divisible by three.  Except on $A\cup B$, parity also makes it even, and
absolute value at most five forces zero.  On $A\cup B$, a value $\pm3$ would
require three $A$ points and an odd number of $B$ points.  A single $B$ point
cannot have zero $q$-coordinate, while three make total length at least six.

The local forms are
\[
 A:\Z u,\quad C:C_qv,\quad B:C_2c\oplus C_qv,
 \quad D:\Z u\oplus C_qv.
\]
Available triples glue the $q$-slopes on $C\cup D$, and available quadruples
glue sign parameters on $A\cup D$.  The map to the CRT target then has cyclic
kernel generated by $6u$, except on $A\cup B$, where it is generated by
$3u+c$.  The normalized $\eta$-value of any additional relation is its
coefficient in this kernel, and the preceding visibility argument forces it
to vanish through degree five.  Hence every obstruction is exactly $\Z$.

The seven presentations may be summarized as
\[
\begin{array}{c|c|c}
\text{base type}&\text{kernel generator}&\text{normalized sign}\\
\midrule
A,\ A\cup C,\ D,\ C\cup D,\ A\cup D,\ A\cup C\cup D
  &6u&\eta/6\\
A\cup B&3u+c&\eta/3.
\end{array}                                                   \tag{9.3a}
\]
The last column denotes the integer coefficient on the cyclic kernel; it is
not division inside an abelian target.  The visibility argument proves that
this coefficient is zero on every row of length at most five.

Six positive $A$ or $D$ points realize $6u$.  On $A\cup B$, take three
positive $A$ points and three $B$ points whose $q$-coordinates sum to zero;
this realizes $3u+c$.  Thus all seven bases close at six.
\end{proof}

\begin{proposition}[The two bridges]\label{prop:bridges}
In both arithmetic regimes the bases
\[
 P\cup P1\cup Q1,\qquad Q\cup P1\cup Q1                    \tag{9.4}
\]
have exact depth five.
\end{proposition}

\begin{proof}
For the first base, the local forms are $xa$, $c_p+xa_p$, and $c_q+yb$.
A mixed triple gives $a_p=a$.  The remaining kernel is generated by
$c_p+c_q$.  No row of length at most four represents it: an odd number of
points is needed in both parity-one boxes.  One $Q1$ point cannot cancel its
$q$-coordinate, while three leave only one $P1$ point, which cannot cancel
its $p$-coordinate.  A length-five row with one $P$ point, one opposite $P1$
point, and three $Q1$ points with zero $q$-sum kills the diagonal parity.
This proves exact depth five.  Exchanging $p,q$ gives the second bridge when
$p,q\ge5$.

The lower bound is uniform in the primes.  A representative of $c_p+c_q$
must use an odd number of points from each parity-one box.  At total length at
most four, the only possible mixed splits are $1+1$ and $1+3$.  The first
leaves both odd coordinates nonzero; in the second, the single point on one
axis cannot be cancelled by points on the other.  Thus the diagonal parity
class genuinely survives all quartic rows.

If $p=3$, the mixed triple on $P\cup P1$ gives $\alpha+2u=0$; with
$3\alpha=0$ this is a $C_6$ parameter.  Adding $Q1$ again leaves only the
diagonal parity kernel, excluded at four and killed by the same five-term
row.  For the exchanged bridge, the $q$-slopes glue and the fourth-order
kernel is $\Z(3u+c)$.  A row of length at most four has zero sign: sign
$\pm3$ would require three $P1$ points and one $Q1$ point, whose
$q$-coordinate cannot vanish.  The explicit relation
\[
 3P1[1]+Q[-y]+Q1[y]=0
\]
represents $3u+c$ at length five.
\end{proof}

\subsection{Assembly of the 255 supports}

The zero orbit splits off harmlessly.  Indeed $e_0$ is itself a length-one
zero-sum row, so adjoining $\Orb1$ leaves every obstruction quotient
unchanged.  Thus $\Orb1$ alone has depth one and every nonempty seven-box base
has two versions of the same depth.

Indeed, for every $d\ge1$,
\[
 \Z^{S\cup\{0\}}=\Z^S\oplus\Z e_0,
 \qquad
 \calL_{\le d}(S\cup\{0\})=\calL_{\le d}(S)\oplus\Z e_0,   \tag{9.4a}
\]
and the same direct sum holds for $K$.  This proves the doubling rule rather
than treating it as a numerical symmetry of the atlas.

\begin{proof}[Proof of Theorem~\ref{thm:profiles}]
The support $E$ is the only depth-two base and contributes two raw supports.
Theorem~\ref{thm:cubic} gives 77 depth-three bases and hence 154 supports.

If $p,q\ge5$, Theorem~\ref{thm:quartic} gives 46 depth-four bases,
Proposition~\ref{prop:bridges} gives two depth-five bases, and
Proposition~\ref{prop:generic-critical} gives one depth-six base.  Therefore
\[
 1,\quad2,\quad2(77)=154,\quad2(46)=92,\quad2(2)=4,\quad2(1)=2, \tag{9.5}
\]
which sums to 255.

If $p=3$, the corresponding numbers of bases are $40,2,7$, by
Theorem~\ref{thm:quartic}, Proposition~\ref{prop:bridges}, and
Proposition~\ref{prop:three-critical}.  Hence
\[
 1,\quad2,\quad154,\quad2(40)=80,\quad4,\quad2(7)=14,        \tag{9.6}
\]
again summing to 255.  Every family was accompanied both by closure and by a
defect at the preceding degree, so these are first-closing depths rather than
upper bounds.  Proposition~\ref{prop:dictionary} identifies them with maximum
separating-atom lengths.
\end{proof}

As checks on the assembly,
\[
 1+2+154+92+4+2=255,
 \qquad
 1+2+154+80+4+14=255.                                      \tag{9.7}
\]
The cubic layer is identical in both regimes.  The twelve-support decrease in
the quartic entry when $p=3$ is transferred exactly to the depth-six entry:
six additional base masks, doubled by the optional zero orbit.  This is the
profile-level trace of the free prime-three sign directions.

Corollary~\ref{cor:unit-compat} now follows from both theorem lines: the
single box $G$ is among the seven critical bases when $p=3$, and among the
generic quartic masks when $3\nmid2pq$.

\section{Galois realization on every stable support}\label{sec:galois}

The preceding sections determine the lattice closing degree on every
$\Aut(C_{2pq})$-stable support.  We now prove that none of those lower bounds
disappears when the time-domain signals are required to be rational or
integer-valued.  The division of ownership is important: the Cubic and
Quartic Skeletons and the depth-five and depth-six presentations supply the
already established lattice classifier; on every support of depth greater
than one, the argument below supplies a Galois-equivariant, nontranslation
phase ratio immediately below its closing degree.  The sole depth-one support
is direct.  Proposition~\ref{prop:direct-realization} then turns each ratio
into rational and integer signal pairs.

We continue to write $n=2pq$ with $p<q$ odd primes and
$\sigma_u(\zeta_n)=\zeta_n^u$.  The box notation is that of
Section~\ref{sec:boxes}.  If the zero orbit is present, every ratio below is
extended by $r_0=1$.

\subsection{Non-torsion orbit phases and the low-depth layers}

The phase families used at depths three and four come from an elementary
norm-one construction.

\begin{lemma}[Non-torsion cyclotomic phase]\label{lem:nontorsion-phase}
For every divisor $m\mid n$ with $m>2$, there is
$z_m\in\Q(\zeta_m)^\times$ such that
$z_m\overline{z_m}=1$ and $z_m$ is not a root of unity.  If $s_m=n/m$, then
\[
 \psi_m(us_m)=\sigma_u(z_m)\qquad(us_m\in\Orb m)             \tag{10.1}
\]
is well defined, Galois equivariant, and satisfies
$\psi_m(-s)=\psi_m(s)^{-1}$.  It is not the restriction of a translation
ratio.
\end{lemma}

\begin{proof}
For $t\in\Q$ put
\[
 z_m(t)=\frac{t-\zeta_m}{t-\zeta_m^{-1}}.
\]
Conjugation inverts this value.  The map $t\mapsto z_m(t)$ is injective on
$\Q$, since equality at $t,u$ gives
$(t-u)(\zeta_m-\zeta_m^{-1})=0$.  A number field contains only finitely many
roots of unity, so some rational $t$ gives the required non-torsion $z_m$.

Two units carrying $s_m$ to the same point have the same restriction to
$\Q(\zeta_m)$, so (10.1) is well defined.  Equivariance is built into the
definition, and the unit $-1$ gives the inverse identity.  Every value of a
translation ratio is a root of unity, whereas every conjugate of $z_m$ is
non-torsion.  Hence $\psi_m$ is not a translation.
\end{proof}

The following observation isolates the logical step used repeatedly below.  It
also makes clear which part comes from the existing lattice classifier and
which part is new in this section.

\begin{lemma}[Closing-degree witness]\label{lem:closing-witness}
Let $S$ be stable and suppose
\(
 \calL_{\le d-1}(S)\subsetneq\calL_{\le d}(S)=K(S).
\)
If a Galois-equivariant ratio $r=(r_s)_{s\in S}$ satisfies the inverse
condition, kills every row of $\calL_{\le d-1}(S)$, and is not a translation,
then it is detected by a row of degree $d$.  Moreover, it is realized by
exact-support rational and integer signal pairs that agree through order
$d-1$ and fail to agree at order $d$.
\end{lemma}

\begin{proof}
If $r$ killed $\calL_{\le d}(S)=K(S)$, the phase-ratio criterion of
Proposition~\ref{prop:ratio} would make it a translation, contrary to the
hypothesis.  Hence some generator introduced at degree $d$ has nontrivial
product.  Proposition~\ref{prop:direct-realization} realizes $r$ by taking
$\widehat f=1$ and $\widehat g=r$ on $S$; its common-denominator rescaling
preserves support, equality of lower autocorrelations, and failure at degree
$d$.
\end{proof}

The zero orbit separates at every degree.  Indeed, $e_0$ is a length-one
zero-sum row and, as in (9.4a),
\[
 K(S\cup\{0\})=K(S)\oplus\Z e_0,\qquad
 \calL_{\le d}(S\cup\{0\})=\calL_{\le d}(S)\oplus\Z e_0. \tag{10.2}
\]
Thus adjoining $\Orb1$ changes neither a witness nor its depth.  The support
$\Orb1$ alone has depth one.

For the depth-two base $E=\Orb2$, take $r_E=2$.  It is rational and invariant,
there is no degree-one relation on $E$, and a translation takes only the
values $\pm1$ there.  The pair row $E+E=0$ closes at degree two, so
Proposition~\ref{prop:direct-realization} proves exact rational and integer
depth two, with or without $\Orb1$.

Each of the 77 depth-three bases other than $E$ contains an orbit $\Orb m$
with $m>2$.  Put $r=\psi_m$ on one such orbit and $r=1$ on all other boxes.
The only relations through degree two are the zero row and inverse pairs, so
Lemma~\ref{lem:nontorsion-phase} makes $r$ invisible through degree two and
nontranslational.  The Cubic Skeleton closes the base at degree three.  This
realizes all 154 raw depth-three rows after the optional zero orbit is restored.
Notice that the construction does not need a choice compatible across
different bases: the theorem asks for a witness on each fixed support.  Once
the orbit $\Orb m$ is chosen, however, all of its Fourier values are forced by
one cyclotomic number and Galois equivariance, so the resulting inverse DFT is
rational rather than merely real.

\subsection{The nine depth-four families}

For a point in a box with $p$-coordinate $a$ or $q$-coordinate $b$, write
$\psi_p(a)$ or $\psi_q(b)$ for the corresponding value in (10.1).  On boxes
not named in the phase column, the ratio is one.  Table~\ref{tab:galois-nine}
is a canonical first-match cover of every base that fails the cubic criterion
and closes at degree four.  The last column records the generic and
prime-three first-match counts; those counts are checks on the routing, not
premises of the cancellation proof.

\begin{table}[ht]
\centering
\scriptsize
\begin{tabularx}{\textwidth}{@{}l p{2.25cm} p{3.35cm} Y c@{}}
\toprule
Family & Mask condition & Nontrivial ratio & Cubic types seeing it &
$d4$ gen./$p=3$\\
\midrule
$N1$ & $G,\neg F,\neg P$ & $\psi_p(a)$ on $P1,G$ & $QGG,QP1G$ & $16/12$\\
$N2$ & $G,\neg F,\neg Q$ & $\psi_q(b)$ on $Q1,G$ & $PGG,PQ1G$ & $8/8$\\
$N3$ & $P1,\neg F,\neg P$ & $\psi_p(a)$ on $P1,G$ & $QGG,QP1G$ & $6/4$\\
$N4$ & $Q1,\neg F,\neg Q$ & $\psi_q(b)$ on $Q1,G$ & $PGG,PQ1G$ & $5/5$\\
$N5$ & $P1,\neg G,\neg P,\neg Q1$ & $\psi_p(a)$ on $P1$ & none & $4/4$\\
$N6$ & $Q1,\neg G,\neg P1,\neg Q$ & $\psi_q(b)$ on $Q1$ & none & $4/4$\\
$N8$ & $\begin{array}{c}E,G\\ \neg F,\neg P1,\neg Q1\end{array}$ & $-1$ on $E$ & none & $1/1$\\
$N9$ & $\begin{array}{c}E,Q1\\ \neg G,\neg P,\neg Q\end{array}$ & $-1$ on $E$ & none & $1/1$\\
$N10$ & $\begin{array}{c}P1,Q1\\ \neg E,\neg F,\neg G\end{array}$ & $-1$ on $P1$ & $PP1P1$; two signs & $1/1$\\
\midrule
Total & & & & $46/40$\\
\bottomrule
\end{tabularx}
\caption{The nine canonical depth-four Galois lifts.}
\label{tab:galois-nine}
\end{table}

We first justify that the table is complete without invoking a finite search.
The necessity half of Theorem~\ref{thm:cubic} covers the complement of its ten
positive clauses by $N1,\ldots,N10$.  The omitted valid family is
\[
 N7:\quad \neg E,\neg F,\neg P,\neg Q.
\]
A nonempty $N7$ mask uses only $P1,Q1,G$.  If it contains $G$, it is in $N1$;
if it does not contain $G$ but contains $P1$, it is in $N3$; otherwise it is
the $Q1$ case of $N4$.  Hence
\[
 N7\subset N1\cup N3\cup N4,                               \tag{10.3}
\]
and the nine displayed families cover every cubic-negative mask.

Next we verify invisibility through degree three.  Inverse pairs cancel by
Lemma~\ref{lem:nontorsion-phase}.  For $N1,N3$, the exhaustive triple list in
Theorem~\ref{thm:cubic} shows that only $QGG$ and $QP1G$ can see the marked
$p$-phase.  Their zero $p$-coordinate forces the two marked arguments to be
$a,-a$.  The $N2,N4$ argument is the same on the $q$-coordinate, using
$PGG,PQ1G$.  The exclusions in $N5,N6$ remove every triple with an unbalanced
marked factor.  In $N8,N9$, every triple containing $E$ would require an
excluded box.  Finally, $N10$ sees only $PP1P1$, where the sign occurs twice.
Thus every row of Table~\ref{tab:galois-nine} kills
$\calL_{\le3}$ and is Galois equivariant.

The six cyclotomic rows are nontranslations by
Lemma~\ref{lem:nontorsion-phase}.  The three sign rows require separate
arguments.  In $N8$, the ratio is one on the generator $1\in G$, forcing a
putative translation parameter to be zero, but it is $-1$ on $E$.  In $N9$,
the point $p\in Q1$ has ratio one, forcing the translation parameter to be
even, whereas $-1$ on $E=pq$ requires it to be odd.  In $N10$, the point
$q\in P1$ with ratio $-1$ forces an odd parameter, while the point $p\in Q1$
with ratio one forces an even parameter.

The Quartic Skeleton says that every base counted in the last column has
$\calL_{\le4}=K$.  Lemma~\ref{lem:closing-witness} therefore applies to each
displayed ratio: a degree-four row detects it, and the rational and integer
realizations have exact depth four.  There are $46$ generic or $40$
prime-three bases, and (10.2) doubles these to $92$ or $80$ supports.  Thus the
last column of Table~\ref{tab:galois-nine} is used only after the symbolic
cancellation and nontranslation arguments have been completed; it is never a
substitute for either argument.

\subsection{Depth five and six}

The two depth-five bases are
\[
 S_p=P\cup P1\cup Q1,\qquad S_q=Q\cup P1\cup Q1.
\]
On either base put $r=-1$ on $P1$ and $r=1$ elsewhere.  This is the $N10$
sign and is not a translation.  If a zero-sum row of length at most four had
product $-1$, it would contain odd numbers of both parity-one boxes.  On
$S_p$, if $Q1$ occurs once, its nonzero $q$-coordinate cannot be cancelled by
the $P$ and $P1$ boxes.  If $Q1$ occurs three times, the length bound leaves
exactly one $P1$ point and no $P$ point, so its nonzero $p$-coordinate cannot
be cancelled.  The argument on $S_q$ is symmetric, with $P1,Q1$ and $p,q$
exchanged.  Hence the sign is invisible through degree four.  It is detected
by the five-term rows
\[
\begin{aligned}
 S_p:&\quad P[-a]+P1[a]+Q1[1]+Q1[1]+Q1[-2],\\
 S_q:&\quad P1[1]+P1[1]+P1[-2]+Q[-b]+Q1[b].
\end{aligned}                                               \tag{10.4}
\]
All shown coordinates are nonzero.  When $p=3$, the first-axis triple
$1,1,-2$ is simply $1,1,1$.  Thus both bridge bases, and their zero-orbit
copies, have exact rational and integer depth five.

Suppose now that $p,q\ge5$.  The only depth-six base is $P1\cup Q1$.  Use the
same sign on $P1$.  A negative product through degree five would require odd
cardinalities in both boxes, so the total length would be even and at most
four.  The preceding $1+1$ and $3+1$ obstruction again rules this out.  The
six-term row
\[
 P1[1]+P1[1]+P1[-2]+Q1[1]+Q1[1]+Q1[-2]                   \tag{10.5}
\]
is zero-sum and contains three negative factors.  It detects the ratio and
proves exact depth six for the base and its zero-orbit copy.

It remains to realize the seven prime-three critical bases.  Put
\[
 A=P1=\Orb6,\quad B=Q1=\Orb{2q},\quad C=Q=\Orb q,\quad
 D=G=\Orb{6q}.                                             \tag{10.6}
\]
They are
\[
 A, A\cup C, A\cup B, D, C\cup D, A\cup D,
 A\cup C\cup D.                                           \tag{10.7}
\]
Choose a non-torsion norm-one $z\in\Q(\zeta_6)^\times$.  On $A,D$, let
$\eps(s)\in\{1,-1\}$ be the nonzero $\F_3$ coordinate and set
$r_s=z^{\eps(s)}$; set $r=1$ on $B,C$.  Every unit modulo $6q$ is
$1$ or $-1$ modulo six.  It acts on $z$ as the identity or conjugation and on
$\eps$ by the same sign, so the ratio is Galois equivariant.

For a zero-sum multiset, let $\eta$ be the sum of the marked exponents.  Its
$\F_3$ coordinate gives $3\mid\eta$.  Except on $A\cup B$, parity also makes
$\eta$ even.  Thus a row of length at most five has $6\mid\eta$ and
$|\eta|\le5$, hence $\eta=0$.  On $A\cup B$, a value $\eta=\pm3$ would need
three $A$ points and an odd number of $B$ points.  One $B$ point cannot cancel
the $q$-coordinate, while three already make total length six.  The ratio is
therefore invisible through degree five on all seven bases.

Degree six detects it explicitly.  Six positive $A$ points work whenever
$A$ is present outside $A\cup B$.  If only $D$ is marked, use three pairs
$D[1,b],D[1,-b]$.  On $A\cup B$, use three positive $A$ points together with
$B[1],B[1],B[-2]$.  The resulting products are $z^6$ or $z^3$, neither one
because $z$ is non-torsion.  The same non-torsion value also excludes a
translation.  Hence all seven bases and their zero-orbit copies have exact
rational and integer depth six.

For reference, the detector assignment is displayed without suppressing any
of the seven cases:
\begin{center}
\small
\begin{tabularx}{0.92\textwidth}{@{}l Y c@{}}
\toprule
Critical base & Degree-six zero-sum detector & Product\\
\midrule
$A$ & six positive $A$ points & $z^6$\\
$A\cup C$ & six positive $A$ points & $z^6$\\
$A\cup B$ & three positive $A$ points and $B[1]+B[1]+B[-2]$ & $z^3$\\
$D$ & $D[1,b]+D[1,-b]$, repeated three times & $z^6$\\
$C\cup D$ & $D[1,b]+D[1,-b]$, repeated three times & $z^6$\\
$A\cup D$ & six positive $A$ points & $z^6$\\
$A\cup C\cup D$ & six positive $A$ points & $z^6$\\
\bottomrule
\end{tabularx}
\end{center}
The coordinates in the middle column sum to zero in both CRT components.
Because $z$ is non-torsion, the last column is nontrivial in every row; because
each listed base already has $\calL_{\le6}=K$, these are genuine closing rows,
not merely upper-bound certificates.

\subsection{The realized pairs and the proof audit}

For every ratio chosen above, the rational pair is completely explicit in
Fourier coordinates.  Namely,
\[
 f_r(x)=\frac1n\sum_{s\in S}\zeta_n^{sx},\qquad
 g_r(x)=\frac1n\sum_{s\in S}r_s\zeta_n^{sx}.
\]
Galois equivariance fixes both sums under every element of
$\Gal(\Q(\zeta_n)/\Q)$; hence $f_r,g_r\in\Q^{C_n}$.  Their Fourier transforms
are respectively $1$ and
$r_s$ at every point of $S$ and zero off $S$, so their support is exactly $S$.
If $D$ clears all time-domain denominators, then $Df_r,Dg_r$ are integer
signals with the same exact Fourier support.  Multiplying both signals by $D$
multiplies each order-$k$ autocorrelation by $D^k$, so it neither creates nor
removes the first separating order.  It also leaves the phase ratio unchanged,
and therefore cannot turn a nontranslation pair into a translation pair.

The proof obligations are summarized in the following table.  Its middle
columns cite the human argument that makes the ratio invisible below the
claimed depth and the independent lattice statement that closes at that
depth.  This separation prevents the finite profile enumeration from being
used as a surrogate for the new realization argument.

\begin{center}
\small
\begin{tabularx}{\textwidth}{@{}c >{\raggedright\arraybackslash}p{2.55cm}
>{\raggedright\arraybackslash}p{3.4cm} Y@{}}
\toprule
Depth & Nonzero bases & Lower-degree cancellation & Closing input or detector\\
\midrule
$1$ & none; zero orbit only & vacuous & the singleton row $e_0$\\
$2$ & $E$ & no degree-one row & the inverse pair $E+E$\\
$3$ & 77 Cubic-Skeleton bases & inverse-pair cancellation for one $\psi_m$ &
the Cubic Skeleton, $\calL_{\le3}=K$\\
$4$ & 46 generic or 40 prime-three bases & the nine rows of
Table~\ref{tab:galois-nine} against the exhaustive cubic types &
the Quartic Skeleton, $\calL_{\le4}=K$\\
$5$ & $S_p,S_q$ & parity plus the $1+1$ and $3+1$ CRT obstructions &
the two rows in (10.4)\\
$6$, generic & $P1\cup Q1$ & parity reduces length at most five to the
same CRT obstruction & the row in (10.5)\\
$6$, $p=3$ & seven bases in (10.7) & $3\mid\eta$, parity, and the separate
$A\cup B$ argument & the seven detectors displayed above\\
\bottomrule
\end{tabularx}
\end{center}

The depth-one row is direct, and the depth-two row uses
Proposition~\ref{prop:direct-realization}, whose hypotheses here are Galois
equivariance, lower-degree cancellation, and nontranslation.  Every row from
depth three onward has supplied all four ingredients required by
Lemma~\ref{lem:closing-witness}: Galois equivariance, inverse symmetry,
lower-degree cancellation, and nontranslation.  The zero-orbit splitting in
(10.2) then transfers each nonzero-base construction to its optional-zero
copy without altering the applicable ingredients.

\subsection{Assembly}

We can now prove the signal-level theorem without changing the lattice
classifier.

\begin{proof}[Proof of Theorem~\ref{thm:uniform-descent}]
The inclusion of signal classes and Proposition~\ref{prop:ratio} give
\[
 \depth_{\Z}(S)\le\depth_{\Q}(S)\le\depth(S).              \tag{10.8}
\]
The depth-one support was handled directly.  For every support with
$\depth(S)>1$, the preceding construction gives a Galois-equivariant ratio
that is not a translation and kills
$\calL_{\le\depth(S)-1}(S)$.  Proposition~\ref{prop:direct-realization}
therefore gives both reverse inequalities.  The three depths are equal.

The underlying nonzero bases are partitioned as
\[
\begin{array}{c|ccccc}
 &d=2&d=3&d=4&d=5&d=6\\
\midrule
p=3&1&77&40&2&7\\
p,q\ge5&1&77&46&2&1.
\end{array}                                                  \tag{10.9}
\]
Restoring the optional zero orbit doubles every base and adds the sole
depth-one support.  This gives exactly the two profiles in
Theorem~\ref{thm:profiles} for both rational and integer signals.
\end{proof}

The theorem establishes thresholds, not a complete moduli description.  The
exact unit-support torus is classified in Section~\ref{sec:signals}; on a
stable support of depth greater than one, the construction above deliberately
records only the Galois-equivariant lower-bound ratio needed for exactness.

\section{Binary set reconstruction on
\texorpdfstring{$C_{2pq}$}{C2pq}}\label{sec:set-reconstruction}

For a subset $A\subset C_n$ write $f_A=\mathbf1_A$ and
$S_A=\supp\widehat f_A$.  Its analytical ordered $k$-deck is exactly the
autocorrelation $M_k(f_A)$ in (3.1); order counts factors, and equivalence in
this subsection means translation only.  Let $\rho_T(A)$ be the least $d$
such that equality of the exact $d$-deck forces a translate of $A$.  This is
the analytical convention used by Keleti--Kolountzakis and, after fixing one
argument at the identity, by Simon \cite{KeletiKolountzakis2006,Simon2017}.

For a nonempty pattern $T\subset C_n$, write $[T]$ for its translation class,
$\mu_A([T])$ for the number of distinct subsets of $A$ in that class, and
$\operatorname{Stab}(T)=\{h\in C_n:T+h=T\}$.  Pebody's 2007 cumulative $d$-deck is the
multiset encoded by the values $\mu_A([T])$ for $1\le |T|\le d$.

\begin{lemma}[Pebody/analytical deck equivalence]
\label{lem:pebody-deck-crosswalk}
Let $1\le d\le n$.  For every $A\subset C_n$, including $A=\varnothing$ and
$|A|<d$, the exact ordered analytical $d$-deck determines Pebody's cumulative
combinatorial $d$-deck and conversely.  More precisely, if
$T=\{0,t_1,\ldots,t_{j-1}\}$ has $j$ distinct elements, then
\[
 M_j(f_A;t_1,\ldots,t_{j-1})
   =|\operatorname{Stab}(T)|\,\mu_A([T]).
\]
Pebody's 2004 count-valued set deck records the left-hand side directly; the
2007 necklace convention records the right-hand multiplicity without the
known stabilizer factor \cite{Pebody2004,Pebody2007}.
\end{lemma}

\begin{proof}
The analytical value counts the translations $x\in C_n$ for which
$x+T\subset A$.  Every distinct translated copy of $T$ contained in $A$ has
exactly $|\operatorname{Stab}(T)|$ such translation witnesses, proving the displayed
identity.  An exact $d$-deck gives every lower order by repeating the zero
shift.  Conversely, in any ordered $d$-tuple, repeated positions collapse to
their set of distinct positions because $\mathbf1_A^m=\mathbf1_A$; the
displayed identity then recovers its analytical value from the cumulative
combinatorial deck.  The same argument gives zero on both sides for every
nonempty pattern when $A=\varnothing$, and it requires no lower bound on
$|A|$.
\end{proof}

The exact deck becomes cumulative for indicators.  If $1\le k\le d$, then
\[
 M_k(f_A;t_1,\ldots,t_{k-1})
 =M_d(f_A;t_1,\ldots,t_{k-1},0,\ldots,0),                 \tag{11.1}
\]
because $f_A^m=f_A$.  This zero-shift identity is false for general weighted
signals and is the first load-bearing binary input.

\begin{proposition}[Supportwise binary crosswalk]
\label{prop:binary-crosswalk}
Every nonempty $A\subset C_n$ satisfies
\[
                         \rho_T(A)\le\depth(S_A).           \tag{11.2}
\]
Equality need not hold.
\end{proposition}

\begin{proof}
Put $d=\depth(S_A)$.  If $d=1$, then $S_A=\{0\}$: a nonzero frequency has a
positive-order kernel relation that degree-one rows cannot generate, and the
zero frequency splits off.  Hence the nonempty binary function $f_A$ is
constant and is reconstructed at order one.

Assume $d\ge2$ and that $B$ has the same exact $d$-deck.  Formula (11.1)
gives equality of the second decks, so Lemma~\ref{lem:support} gives
$S_B=S_A=:S$.  On this common exact support set
$r_s=\widehat f_B(s)/\widehat f_A(s)$.  The Fourier monomial identity and
(11.1) say that $r$ kills $\calL_{\le d}(S)$.  Since
$\calL_{\le d}(S)=K(S)$, Proposition~\ref{prop:ratio} makes $r$ a translation
character.  Thus $B$ is a translate of $A$.
\end{proof}

For strictness, a singleton in $C_{30}$ has full Fourier support, whose
closing depth in the present classifier is three, while all singletons form one translation orbit and
are determined by their first deck.  Hence $\rho_T(A)=1<3=\depth(S_A)$; only
the upper bound in (11.2) is used below.

\subsection{The deep-support exclusion}

Fix distinct odd primes $p<q$ and use the CRT coordinates of
Section~\ref{sec:boxes}.  The complete inverse-Fourier dictionary, before the
constant orbit $\Orb1$, is
\[
\begin{array}{c|c|c@{\qquad}c|c|c}
E&\Orb2&(-1)^\varepsilon e &P&\Orb p&U(x)\\
Q&\Orb q&T(y) &P1&\Orb{2p}&(-1)^\varepsilon V(x)\\
Q1&\Orb{2q}&(-1)^\varepsilon W(y)&F&\Orb{pq}&R(x,y)\\
G&\Orb{2pq}&(-1)^\varepsilon Z(x,y)&&&
\end{array}                                                  \tag{11.3}
\]
Here $U,T,V,W$ have zero mean in their displayed prime coordinate, while
$R,Z$ have no zero frequency in either prime coordinate.  Exact presence of
a box means that its displayed component is nonzero.  Every nonempty
indicator also has $\Orb1$, since $\widehat f_A(0)=|A|>0$, and adjoining it
does not change depth by (10.2).  Moreover, $f_A$ is rational-valued, so
(3.3) makes $S_A$ Galois-stable and the profile theorem applies.

Theorem~\ref{thm:profiles} leaves exactly the following bases above depth
four; the mandatory $\Orb1$ is suppressed in the table:
\[
\begin{array}{c|c|c}
&\text{depth five}&\text{depth six}\\ \hline
p,q\ge5&P\cup P1\cup Q1,\ Q\cup P1\cup Q1&P1\cup Q1\\
p=3&P\cup P1\cup Q1,\ Q\cup P1\cup Q1&
\begin{array}{c}P1,\ P1\cup Q,\ P1\cup Q1,\ G,\\
Q\cup G,\ P1\cup G,\ P1\cup Q\cup G
\end{array}
\end{array}                                                   \tag{11.4}
\]
Thus a binary upper bound four is equivalent to excluding every row of
(11.4) as an exact Fourier support.

There is also a useful elementary mask-polynomial obstruction for part of this
list.  General lower bounds for prescribed cyclotomic mask-polynomial divisors
are studied in \cite{KissLabaMarshallSomlai2026}, but no such general bound is
needed here.  For $A\subset C_{2pq}$ put
$A(X)=\sum_{a\in A}X^a$.  Absence of the Fourier orbit of order $s$ is
equivalent to $\Phi_s(X)\mid A(X)$.  For $P1\cup Q1$ the absent-order set is
$\{2,p,q,pq,2pq\}$; when $p=3$, the corresponding sets for $P1$, $G$, and
$P1\cup G$ are respectively
$\{2,p,q,2q,pq,2pq\}$, $\{2,p,q,2p,2q,pq\}$, and
$\{2,p,q,2q,pq\}$.  Every one of these four sets contains $2,p,q$.
The three cyclotomic polynomials are distinct monic irreducibles in
$\mathbb Z[X]$.  By Gauss's lemma their individual divisibilities hold in
$\mathbb Z[X]$, and pairwise coprimality therefore gives
\[
 \Phi_2(X)\Phi_p(X)\Phi_q(X)\mid A(X).
\]
Evaluation at $X=1$ gives
\[
 2pq=\Phi_2(1)\Phi_p(1)\Phi_q(1)\mid A(1)=|A|.
\]
An indicator with any of the four exact supports is nonempty and proper:
$\Orb1$ is mandatory, while the full-group indicator has no nontrivial
Fourier orbit.  Thus $0<|A|<2pq$, contradicting this divisibility.  This direct argument
does not exclude the two bridges or the remaining prime-three rows in
(11.4).  The argument below is retained because it excludes the entire list
uniformly.

\begin{lemma}[Two finite-set rigidity facts]\label{lem:binary-rigidity}
If a nonempty finite $X\subset\C$ satisfies $X+h=X$, then $h=0$.  If
$X,Y\subset\C$ are nonempty finite sets and $|X+Y|\le2$, then one of $X,Y$
is a singleton.
\end{lemma}

\begin{proof}
For the first assertion, iteration of a nonzero $h$ would put infinitely many
distinct points $x+mh$ in $X$.  For the second, if both sets had at least two
points, each would have exactly two.  Two distinct translates of, say, $Y$
would then both equal the same two-point sumset, giving a forbidden nonzero
translation period of $Y$.
\end{proof}

\begin{theorem}[Binary exclusion of every deep support]
\label{thm:binary-deep-exclusion}
No base in (11.4), after restoring $\Orb1$, is the exact Fourier support of a
binary indicator on $C_{2pq}$.
\end{theorem}

\begin{proof}
Assume first $p,q\ge5$.  On the critical base $P1\cup Q1$ the inverse form is
\[
 f(\varepsilon,x,y)=c+(-1)^\varepsilon\bigl(V(x)+W(y)\bigr). \tag{11.5}
\]
Both summands are nonconstant.  Adding the two parity slices shows that
$2c\in\{0,1,2\}$.  The extreme values force $V+W=0$ and contradict exact
support.  Otherwise $c=1/2$ and
$V(C_p)+W(C_q)\subset\{-1/2,1/2\}$.  Lemma
\ref{lem:binary-rigidity} makes one summand constant; its zero mean makes it
zero, again contradicting exact support.

On $P\cup P1\cup Q1$ one has
\[
 f(\varepsilon,x,y)=c+U(x)+(-1)^\varepsilon(V(x)+W(y)).    \tag{11.6}
\]
For fixed $x$, the sum of the parity slices is $2(c+U(x))$.  If it were zero
or two, both binary slices would be fixed for every $y$ and their difference
would make $W$ constant, contrary to exact $Q1$.  The sum is therefore one
for every $x$, so $U$ is constant; its zero mean gives $U=0$, contrary to
exact $P$.

The other bridge has
$f=c+T(y)+(-1)^\varepsilon(V(x)+W(y))$.  Now the parity-slice sum is
$2(c+T(y))$, and the same argument, using exact $P1$ to keep $V$
nonconstant, forces the zero-mean term $T$ to vanish.  This also proves both
bridge exclusions when $p=3$.

It remains to treat the seven $p=3$ critical bases.  Identify
$C_2\times C_3$ with $C_6$.  If a binary $h:C_6\to\{0,1\}$ has Fourier
support in $\Orb1\cup\Orb6$, vanishing of the order-three frequencies gives
\[
 h_0+h_3=h_1+h_4=h_2+h_5=:s.                              \tag{11.7}
\]
For $s=0,2$ the function is constant.  For $s=1$ it has three ones, whereas
vanishing at the order-two frequency would require
$h_0+h_2+h_4=h_1+h_3+h_5$, impossible because the two integer sides have odd
total.  Thus every such slice is constant.

Write $\mathsf A=P1$, $\mathsf B=Q1$, $\mathsf C=Q$, and $\mathsf D=G$.
For each fixed $y\in C_q$, all six nonexceptional branches have slice support
contained in $\Orb1\cup\Orb6$.  To make the completeness check visible, their
inverse forms and contradictions are listed separately:
\begin{center}
\small
\begin{tabularx}{0.96\textwidth}{@{}lYY@{}}
\toprule
Base & Slice form, with $y$ fixed & Component killed by slice constancy\\
\midrule
$\mathsf A$ & $c+u(t)$ & $u$, hence exact $\mathsf A$\\
$\mathsf A\cup\mathsf C$ & $c+s(y)+u(t)$ & $u$, hence exact $\mathsf A$\\
$\mathsf D$ & $c+z(t,y)$ & $z$, hence exact $\mathsf D$\\
$\mathsf C\cup\mathsf D$ & $c+s(y)+z(t,y)$ & $z$, hence exact $\mathsf D$\\
$\mathsf A\cup\mathsf D$ & $c+u(t)+z(t,y)$ & both $\mathsf A$ and $\mathsf D$\\
$\mathsf A\cup\mathsf C\cup\mathsf D$ &
$c+s(y)+u(t)+z(t,y)$ & both $\mathsf A$ and $\mathsf D$\\
\bottomrule
\end{tabularx}
\end{center}
In the last two rows, Fourier transformation in $y$ separates the zero
$y$-frequency $\mathsf A$ component from the nonzero $\mathsf D$ components.
The only branch not in the table is $\mathsf A\cup\mathsf B$.

On that exceptional base,
\[
 f(t,y)=c+u(t)+(-1)^t w(y),                                \tag{11.8}
\]
where $u$ has exact support $\Orb6=\{1,5\}$ and $w$ is nonconstant.  For
each even $t$, the nonconstant set $c+u(t)+w(C_q)$ is contained in
$\{0,1\}$ and hence equals it.  Comparing two even values and applying the
first part of Lemma~\ref{lem:binary-rigidity} shows that $u$ is constant on
even residues; the odd residues give the same conclusion.  Thus
$u(t+2)=u(t)$.  A period-two function on $C_6$ has Fourier support in
$\{0,3\}=\Orb1\cup\Orb2$, disjoint from $\Orb6$, so $u=0$, the final
contradiction.
\end{proof}

\subsection{Exact reconstruction and the reflection quotient}

\begin{proof}[Proof of Theorem~\ref{thm:set-reconstruction}]
Every nonempty binary exact support has depth at most four by Theorem
\ref{thm:binary-deep-exclusion} and the complete profile theorem.  Proposition
\ref{prop:binary-crosswalk} therefore gives
$r_{\rm set}(C_{2pq})\le4$; the empty set is determined by its first deck.

For the reverse inequality put $k=pq\ge15$.  Keleti--Kolountzakis prove that,
in $C_{2k}$,
\[
 \{0\}\cup\{3,\ldots,k-1\}\cup\{k+1,k+2\},\qquad
 \{0,1\}\cup\{3,\ldots,k-1\}\cup\{k+2\}                \tag{11.9}
\]
have the same analytical three-deck but are not translates
\cite[Theorem~2.22]{KeletiKolountzakis2006}.  Hence order three is
insufficient and the value is four.
\end{proof}

Keep the deck oriented, but now call two outputs equivalent when one is a
translation or a reflected translation of the other; denote the resulting
number by $r_{\rm set}^{T/I,{\rm or}}$.  This changes the output quotient, not
the data being measured.

\begin{corollary}[Oriented deck modulo translations and reflections]
\label{cor:set-reconstruction-ti}
For distinct odd primes $p<q$,
\[
              r_{\rm set}^{T/I,{\rm or}}(C_{2pq})=4.       \tag{11.10}
\]
\end{corollary}

\begin{proof}
Theorem~\ref{thm:set-reconstruction} gives the upper bound.  For the lower
bound set $m=q$, $\bar n=2p$, and represent $C_{2pq}$ by $qx+i$ with
$x\in C_{2p}$ and $i\in C_q$.  In $C_{2p}$ put
\[
 H_A=\{0,2,\ldots,2p-2\},\qquad H_B=\{0,1,\ldots,p-1\}.
\]
In $C_q$ let $J_B=\{0,1,-1\}$, $J_A=C_q\setminus J_B$, and set
$\ell_{-1}=1$, $\ell_i=0$ otherwise.  Define
$D_i=H_A+\ell_i$ for $i\in J_A$ and $D_i=H_B+\ell_i$ for
$i\in J_B$, and
\[
 \mathcal A=\{qx+i:x\in D_i,\ i\in C_q\},\qquad
\mathcal A'=\{qx+i:x\in D_i+2\mathbf 1_{\{i=0\}},\ i\in C_q\}. \tag{11.11}
\]

This is Simon's Proposition~3.11 with $i_0=0$ and $\delta=2$.  Its only
nonvacuous equation is at $j=1$:
$\ell_{-1}+\ell_1=1=2\ell_0+2-1$ in $C_{2p}$, so the two sets have equal
combinatorial three-decks.  They have size $pq$, and Simon's Corollary~1.41
therefore transfers equality to the oriented analytical three-deck.  Since
$q$ is prime and $|J_B|=3$, $J_B$ is not a subgroup coset; the consequence
of Proposition~3.13 excludes translations.  At $j=2$ its reflection test has
$\ell_{-2}+\ell_2=0$ but right side $1$ modulo two, excluding reflected
translations.  Thus order three fails even in the coarser output quotient,
proving (11.10) \cite[Corollary~1.41 and Propositions~3.11, 3.13]{Simon2017}.
\end{proof}

\subsection{Load-bearing controls and theorem boundary}

The binary hypothesis cannot be replaced even by a three-letter alphabet.
The function $(0,0,1,2,2,1)$ on $C_6$ has exact Fourier support
$\Orb1\cup\Orb6$: its coefficients are $6$ at zero and
$-3\pm i\sqrt3$ at the two order-six frequencies, with every other
coefficient zero.  Thus the binary slice argument at (11.7) is genuinely an
idempotent two-value phenomenon.

Nor does Theorem~\ref{thm:binary-deep-exclusion} collapse the weighted signal
problem.  The integer functions
\[
 (14,7,-7,-14,-7,7),\qquad (2,-11,-13,-2,11,13)            \tag{11.12}
\]
on $C_6$ have exact support $\Orb6$, agree at every autocorrelation through
order five, and are not translates.  Their all-zero-shift sixth moments are
$15529668$ and $13196868$, respectively.  Direct Fourier multiplication
therefore retains the depth-six obstruction outside the binary class.

Finally, the two Keleti--Kolountzakis sets in (11.9) satisfy
$F=(k+2)-E$: they are reflected translates.  Their published pair proves the
translation-only lower bound but cannot prove Corollary
\ref{cor:set-reconstruction-ti}.  The separate Simon specialization
(11.11), including the failed reflection test, is therefore logically
necessary rather than a second presentation of the same witness.

\begin{proofboundary}
The result is restricted to binary indicators on $C_{2pq}$ with $p<q$
distinct odd primes.  It asserts neither a ternary or weighted analogue nor
all even squarefree orders, orders with more than two odd prime factors,
noise stability, or noncyclic reconstruction.  The Simon corollary keeps the
analytical deck oriented.  Pebody's general even-order conjecture remains a
separate problem outside this theorem.
\end{proofboundary}

\section{Interpretation and prior-art boundary}\label{sec:interpretation}

The common invariant of the paper is the filtration
\[
 \calL_{\le d}(S)\subset K(S).
\]
It has three readings that should not be conflated.  Its quotient-group
completion is the supportwise separating-atom invariant of
Proposition~\ref{prop:dictionary}; its lattice points are the first dilations
of the zero-sum face (2.5); and its complex character group is the phase
ambiguity modulo translations in Proposition~\ref{prop:ratio}.  All three
readings now give the same closing threshold on every stable $C_{2pq}$
support: Section~\ref{sec:galois} realizes every positive-order failure below
closure by rational and integer signals, while the depth-one support is
direct.  A complete parametrization of all surviving
rational ratios is asserted only on the exact unit support.

The two algebraic readings may be compressed as
\[
\begin{array}{ccl}
\calL_{\le d}(S)=K(S)
&\Longleftrightarrow&\text{all complex invisible ratios are translations},\\
&\Longleftrightarrow&\text{all separating atoms over }S\text{ have length }
\le d.
\end{array}                                                   \tag{12.1}
\]
For rational signals, equality gives sufficiency immediately, but failure
initially produces only a complex character obstruction.  Realizing it by two
rational Fourier vectors requires Galois covariance.  Section~\ref{sec:galois}
constructs such a lower-bound ratio on every stable $C_{2pq}$ support of depth
greater than one, while Section~\ref{sec:signals} gives the stronger full
ambiguity classification on $\units n$.

The historical higher-autocorrelation literature established translation
invariance, support-generation and ratio-character uniqueness mechanisms,
and global finite-cyclic bounds
\cite{AdlerKonheim1962,McLaughlinRaviv1968,ChazanWeiss1970,
KakaralaIverson1993,GrunbaumMoore1995}.  Konyagin--Lev supply the universal Freiman ambient group
used in Section~\ref{sec:units} \cite{KonyaginLev2000}; the modern
separating-invariant works supply the zero-sum generation criterion,
non-closed-field Galois-stable criterion, quotient-group and degree language
\cite{Domokos2017,Domokos2023,Domokos2026,
ScheflerZhaoZhong2026,Huang2026}; and the recent
autocorrelation papers supply the exact Fourier and rationality criteria and
the support-specific questions \cite{AgulnickBusickWarner2026,
CasperOrozco2026}.  The zero-sum face reformulation connects the result to the
polyhedral counting framework of Han--Wang--Zhang--Zhang
\cite{HanWangZhangZhang2026}.

For subsets, Pebody supplies the finite-abelian reconstruction framework, the
cyclic upper bound six, the multiset classification and the even-order
value-four conjecture \cite{Pebody2004,Pebody2007}.  Together with
Keleti--Kolountzakis's even-order three-deck obstruction, that classification
already gives the exact infinite families $C_{2^a}$ for $a\ge4$ and
$C_{2\ell^k}$ for primes $\ell>3$ whenever $2\ell^k>10$
\cite{KeletiKolountzakis2006}.  The family $C_{2pq}$ treated here is disjoint
from both.  Kiss--{\L}aba--Marshall--Somlai study general mask-polynomial
lower bounds \cite{KissLabaMarshallSomlai2026}.  For four of the deep support
patterns used here, the needed obstruction instead follows directly by
evaluating the three prime-power cyclotomic divisors at $1$; the remaining
rows still require the uniform binary argument.  The lower bound in
Theorem~\ref{thm:set-reconstruction} is the Keleti--Kolountzakis pair; the
translation/reflection lower bound is a specialization of Simon's deck
construction and equivalence tests \cite{Simon2017}.  The binary increment
here is the uniform exclusion of all deep $2pq$ supports, not ownership of
these general mechanisms.

The overlap with Domokos's 2026 criterion is architectural and direct:
Theorem~5.4 there decides separation by testing integral generation on every
Galois-stable character subset of a regular representation.  Here a support
$S$ is fixed first, and the object computed is the least degree at which its
block-monoid group completion reaches $K(S)$.  The general criterion therefore
owns the field and support framework; it does not supply the local CRT
presentations, the profiles $(1,2,154,80,4,14)$ and
$(1,2,154,92,4,2)$, or the rational norm-one classification on the unit row.

Within that boundary, the contribution assembled here is one theorem chain.
For unit supports
of all even cyclic groups, the fourth-order quotient has a sharp dichotomy,
the exceptional branch closes at six, and its entire rational phase family is
the norm-one torus over $\Q(\zeta_6)$ modulo residual translations.  For
$C_{2pq}$, the local presentations, Cubic Skeleton, Quartic Skeleton, bridges,
and critical families classify every one of the 255 stable supports; the nine
canonical Galois lifts, two bridge signs, and depth-six phases realize every
nontrivial first failure over both $\Q$ and $\Z$.  Their literal overlap is the
unit box, where the two independent derivations agree.

The regime change has a local explanation.  If $3\nmid2pq$, every parity-one
punctured line has split by degree four into a parity constant and an
odd-primary slope; only the diagonal parity on $P1\cup Q1$ survives later.
When $p=3$, the $P1$ and $G$ boxes retain integral sign lifts, and seven masks
preserve one through degree five.  The difference between the two profiles is
therefore propagated from one local change in Table~\ref{tab:local} through
the same connector system.

\begin{table}[ht]
\centering
\small
\begin{tabularx}{\textwidth}{@{}YY@{}}
\toprule
Established here & Not asserted here\\
\midrule
All-even unit quotient and exact degree-six closure & Arbitrary non-stable
support classification\\
Complete rational ambiguity family on the exact unit support & Rational
ambiguity-torus classification on every row of the 255-support atlas\\
Exact rational and integer thresholds on all 255 stable supports, with
explicit lower-bound pairs whenever the depth exceeds one &
Signals on non-stable supports, positivity, or fixed alphabets\\
Exact local separating-degree profile on stable $C_{2pq}$ supports & Ordinary
separating Noether number or connector minimality\\
Uniform symbolic Cubic and Quartic Skeletons & Noise stability, positivity,
or finite-alphabet reconstruction\\
Exact binary set-reconstruction number four on $C_{2pq}$ & Pebody's
conjecture for all even cyclic orders\\
Oriented-deck value four modulo translations/reflections & A
reflection-symmetrized deck or a weighted analogue\\
\bottomrule
\end{tabularx}
\caption{The theorem boundary of the unified paper.}\label{tab:boundary}
\end{table}

Several stronger-sounding statements are deliberately absent.  We do not
claim absolute priority, a complete ambiguity-torus parametrization on every
atlas row, a classification for arbitrary non-stable supports, or a
filtration through all cyclotomic subfields.  We also do not claim the full
even cyclic set-reconstruction conjecture.  Nor do the exact-arithmetic replays in
Appendix~\ref{app:replay} replace any uniform proof.  They audit the theorem
architecture and its finite routing only.

The computations do have a reproducibility role.  They check Boolean
exhaustiveness, connector images, endpoint branches, and independent Smith
presentations.  Mutation controls reject missing X10B sign glue, altered
failure sets, and corrupted atlases.  The direction of dependence remains
unchanged: the written lemmas imply the theorem, while the receipts test their
implementation and transcription.

The maximum orbit-stable local separating degree on $C_{2pq}$ is therefore
six in both arithmetic regimes, but the locus attaining it changes sharply:
one generic parity bridge becomes seven prime-three sign families.  That
change is already visible in the unit-support dichotomy and is explained
locally by the free sign directions in Table~\ref{tab:local}.  This is the
structural link between the two halves of the paper.

Several separate questions remain natural: a complete rational ambiguity
parametrization on every atlas row, analogous Skeletons for higher-rank groups,
and robust reconstruction from approximate data.  They require, respectively,
a finer cocycle/descent analysis, a larger orbit geometry, and quantitative
conditioning estimates.  The exact cyclic result here is a base case for
those directions, not a claim to solve them.

\appendix
\section{Local reductions and uniform connector schemata}\label{app:connectors}

In CRT coordinates write
\[
\begin{gathered}
P[a]=(0,a,0),\quad Q[b]=(0,0,b),\\
P1[a]=(1,a,0),\quad Q1[b]=(1,0,b),\\
F[a,b]=(0,a,b),\quad G[a,b]=(1,a,b),\quad E=(1,0,0).
\end{gathered}
\]

\subsection{Expanded local reductions}

We record the endpoint details suppressed from
Proposition~\ref{prop:local-boxes}.  Let a target-valued function kill the
appropriate rows.

On a parity-zero punctured line, pairs give $f(-x)=-f(x)$ and triples give
\[
 f(x+y)=f(x)+f(y)\qquad(x,y,x+y\ne0).                        \tag{A.1}
\]
Fixing a generator of the prime cycle and walking through its nonzero
multiples proves $f(x)=xu$, $ru=0$.  On a parity-one line there are no odd
rows.  For $r\ge5$, the quadruple $(x,1,1,-x-2)$ and its pair reductions give
the recurrence
\[
 f(x+2)-f(x)=2f(1).                                         \tag{A.2}
\]
The translation-by-two cycle on $C_r$ becomes a path after deleting zero, so
(A.2) determines $f(x)=c+xu$.  Opposite pairs give $2c=0$.
For $r\ge7$, the row $(2,2,2,r-6)$ gives $4c+ru=0$ and therefore
$ru=0$.  For $r=5$, the separate row $(1,1,1,2)$ gives $4c+5u=0$ and
therefore $5u=0$.  Conversely $c+xu$ kills every even zero-sum row.  For
$r=3$, each quartic row has two
points from each sign class, so the quotient remains $\Z$.

For the parity-zero rectangle $F$, suppose first $p,q\ge5$.  Pairs and
triples give partial additivity.  For $s\in C_p$ define
\[
 \Delta_s(x,y)=f(x+s,y)-f(x,y)
\]
when both endpoints are in the punctured rectangle.  Given two base points,
choose $c$ outside
\[
 \{0,-s,-x-s,-x'-s\}
\]
and $d$ outside $\{0,-y,-y'\}$.  The choices exist for $p\ge5,q\ge7$;
at $p=5$, at most four classes are forbidden and the fifth remains.  Applying
partial additivity to
\[
 (x+s,y)+(c,d)=(x,y)+(c+s,d)                                \tag{A.3}
\]
and to the primed version makes $\Delta_s$ base-point independent.  A second
auxiliary point proves $\Delta_{s+t}=\Delta_s+\Delta_t$.  Repeating vertically
gives $f(a,b)=c+au+bv$, $pu=qv=0$.  An opposite pair gives $2c=0$ and the
triple $(1,1),(1,1),(-2,-2)$ gives $3c=0$, hence $c=0$.

When $p=3$, set $h(b)=f(1,b)$ and recover the other sheet from pairs.  A
triple has zero $C_3$ coordinate precisely when its three signs agree.  Thus
pair sums having the same nonzero total have the same $h$-sum.  To cross a
zero total, choose a bridge point outside at most four $q$-classes; this works
at $q=5$.  The resulting difference equation yields
$h(b)=u+bv$, $3u=qv=0$, and hence $f(a,b)=au+bv$.

For the parity-one rectangle $G$ in the generic branch, the four points
\[
 (1,x+s,y),\ (1,-x,-y),\ (1,x',y'),\ (1,-x'-s,-y')          \tag{A.4}
\]
sum to zero whenever their coordinates are nonzero.  Pair reduction of (A.4)
makes horizontal differences base-point independent; the vertical argument
is identical.  This gives $c+au+bv$ with $2c=pu=qv=0$.  If $p=3$, every
quartic row contains two signs of each kind and becomes a Freiman relation on
$C_q^\times$.  Therefore $h(b)=u+bv$ with $u$ free and $qv=0$.  These
arguments prove every row of Table~\ref{tab:local}, including the smallest
generic prime.

\subsection{The fourteen structural types}

Every displayed parameter is nonzero, and every derived parameter is required
to be nonzero.  The following table gives the fourteen structural types; an
exchanged orientation means $p\leftrightarrow q$ and $P\leftrightarrow Q$,
$P1\leftrightarrow Q1$.

\begin{longtable}{@{}p{1.25cm}p{2.85cm}p{9.0cm}@{}}
\toprule
Type & Box count & Uniform zero-sum schema\\
\midrule
\endfirsthead
\toprule
Type & Box count & Uniform zero-sum schema\\
\midrule
\endhead
X1 & $0000012$ & $F[-2a,-2b]+G[a,b]+G[a,b]$\\
X2 & $0102000$ & $P[-2a]+2P1[a]$; exchange\\
X3 & $0100002$ & $P[-2a]+G[a,b]+G[a,-b]$; exchange\\
X4 & $0001011$ & $P1[a]+F[c,b]+G[-a-c,-b]$; choose
$a,c,a+c\ne0$; exchange\\
X5 & $1000011$ & $E+F[a,b]+G[-a,-b]$\\
X6 & $0100020$ & $P[-2a]+F[a,b]+F[a,-b]$; exchange\\
X7 & $0001110$ & $P1[a]+Q1[b]+F[-a,-b]$\\
X8 & $1101000$ & $E+P[a]+P1[-a]$; exchange\\
X9 & $0011001$ & $Q[b]+P1[a]+G[-a,-b]$; exchange\\
X10A & $0001003$ &
$P1[-c]+G[a,b]+G[-a,b]+G[c,-2b]$; exchange\\
X10B & $0001003$ &
$P1[a]+G[-a,b]+G[c,d]+G[-c,-b-d]$; exchange\\
X11 & $1000003$ & $E+G[a,b]+G[a,b]+G[-2a,-2b]$\\
X12 & $1003000$ & $E+P1[a]+P1[a]+P1[-2a]$; exchange\\
X13 & $0002020$ & $2P1[a]+F[-a,b]+F[-a,-b]$; exchange\\
X14 & $0111100$ & $P[a]+Q[b]+P1[-a]+Q1[-b]$\\
\bottomrule
\end{longtable}

A count string uses the order $(E,P,Q,P1,Q1,F,G)$.  Substitution proves each
row coordinate by coordinate.  Multiplication by $-1$ or $-2$ preserves
nonzero coordinates over odd primes.  For X4 one may choose $a=c=1$; then
$a+c=2\ne0$.  For X10B choose $a=c=b=d=1$; the derived entries are $-1$ and
$-2$.  Thus every schema is available at the endpoints $p=3$ and $q=5$.

The A and B choices of X10 share a box-count type but have different images
in the local presentation.  X10B is needed for the $P1-G$ slope edge in (8.3)
and for the integral relation $u=g$ in (8.4).  This parameter distinction is
why a count-pattern catalogue alone is insufficient for the Quartic
Skeleton.

For completeness, the connector functions are partitioned as follows.
X2, X3, and X6 attach prime-axis slopes to odd lines or rectangles.  X1, X4,
X7, X9, X10B, X13, and X14 compare rectangle slopes and cross-box parity.
X5, X8, X10A/B, X11, and X12 anchor parity constants.  Since two is invertible
in both odd-primary layers, a doubled slope difference imposes the same
equality as an undoubled one.  In the $p=3$ integral sign layer the integer
coefficients are retained, producing precisely the rows (8.4).

\subsection{Connector images in the prime-three layer}

For $p=3$, discard the already separated $C_q$ component and use the
generators $(e,p,u,c,f,g)$ of Section~\ref{sec:quartic}.  The required images
are
\[
\begin{array}{c|c|c}
\text{type}&\text{support}&\text{integral image}\\
\midrule
X1&F,G&f+2g\\
X2&P,P1&p+2u\\
X3&P,G&p+2g\\
X6&P,F&p+2f\\
X13&P1,F&2u-2f\\
X10B&P1,G&u-g\\
X11&E,G&e+3g\\
X12&E,P1&e+3u\\
X12^*&E,Q1&e+c\\
X10B^*&Q1,G&c+3g\\
X7&P1,Q1,F&u+c-f\\
X14&P,Q,P1,Q1&p-u+c.
\end{array}                                                   \tag{A.5}
\]
Substitution of the local forms into each parameterized zero-sum row gives
this table.  Every image vanishes under
$(e,p,u,c,f,g)\mapsto(3,4,1,3,4,1)$ in $C_6$.  If a chosen schema also has a
$C_q$-slope component, two parameter values isolate it by
Lemma~\ref{lem:isolation}.  Thus (A.5) is an integral presentation, not the
result of evaluating at one value of $q$.

In the generic branch, primary projection turns the same substitutions into
graph edges.  The $p$-slope graph on $P,P1,F,G$ and the $q$-slope graph on
$Q,Q1,F,G$ are complete.  On parity coordinates, X12 and X11 connect $E$ to
$P1,Q1,G$; X10B and its exchange connect the odd lines to $G$; X7 or X14
provides the remaining $P1-Q1$ comparison under the support conditions stated
in Section~\ref{sec:quartic}.  These images account for every use of the
connector table in the proof.

\subsection{Two exact closing rows}

The generic critical pair $P1\cup Q1$ closes by combining the two triples
$(1,1,-2)$, one in each odd coordinate line.  For the prime-three family, six
positive $P1$ or $G$ points give the $6u$ generator.  On $P1\cup Q1$, three
positive $P1$ points and three $Q1$ points with zero $q$-sum give $3u+c$.
These are existence constructions over every admissible prime, not residue
samples.

\section{Boolean routing and exact mask lists}\label{app:boolean}

The hexadecimal encoding assigns bit values
\[
 E=0x01,\ P=0x02,\ Q=0x04,\ P1=0x08,\ Q1=0x10,
 \ F=0x20,\ G=0x40.                                         \tag{B.1}
\]
For example, $0x1a=P\cup P1\cup Q1$.  The zero orbit is not a bit in this
encoding; it is adjoined after classifying the 127 nonempty base masks.

\subsection{The 77 cubic masks}

Evaluating the ten clauses of (7.1) by the eight assignments of $(E,P,Q)$
gives the counts
\[
\begin{array}{c|rrrrrrrr|c}
(E,P,Q)&000&100&010&110&001&101&011&111&\text{total}\\
\midrule
\#&6&5&9&9&9&9&15&15&77.
\end{array}                                                   \tag{B.2}
\]
Here each three-character label lists the truth values in the displayed
order $(E,P,Q)$.  For each fixed triple, the count is obtained by substituting
in (7.1) and enumerating the
sixteen assignments of $(P1,Q1,F,G)$; thus (B.2) is a sixteen-case elementary
truth-table count, not a computational theorem premise.

The following matrix expands every positive clause.  ``Optional'' means that
the indicated box may be either selected or absent under that clause; each
line is used only when it is selected.  The symbols $e,x,y,z$ denote the
values on $E,P1,Q1,G$.  A semicolon separates the base normalization from the
optional attachments.

\begingroup
\scriptsize
\begin{table}[p]
\centering
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{1.35cm}
>{\raggedright\arraybackslash}p{2.25cm}
>{\raggedright\arraybackslash}p{2.55cm}
>{\raggedright\arraybackslash}p{1.45cm}Y@{}}
\toprule
Clause & Box handled & Cubic row used & Lemma part & Resolved generator or
restriction\\
\midrule
$T_1$ & base $F,G$ & $F+2G$ & (4) & $z=\eta+a\phi+b\psi$\\
$T_1$ & optional $P$ & $P+2F$ & (2) & $\alpha=\phi$\\
$T_1$ & optional $Q$ & $Q+2F$ & (2) & $\beta=\psi$\\
$T_1$ & optional $P1$ & $P1+F+G$ & (5) & $x=\eta+a\phi$\\
$T_1$ & optional $Q1$ & $Q1+F+G$ & (5) & $y=\eta+b\psi$\\
$T_1$ & optional $E$ & $E+F+G$ & (5) & $e=\eta$\\
\midrule
$T_2$ & base $P,P1,F$ & $P+2P1$; $P+2F$ & (1), (2) &
$x=\eta+a\alpha$ and $\phi=\alpha$\\
$T_2$ & optional $Q$ & $Q+2F$ & (2) & $\beta=\psi$\\
$T_2$ & optional $Q1$ & $P1+Q1+F$ & (5) & $y=\eta+b\psi$\\
$T_2$ & optional $G$ & $P1+F+G$ & (5) & $z=\eta+a\alpha+b\psi$\\
$T_2$ & optional $E$ & $E+P+P1$ & (5) & $e=\eta$\\
\midrule
$T_3$ & base $Q,Q1,F$ & $Q+2Q1$; $Q+2F$ & (1), (2) &
$y=\eta+b\beta$ and $\psi=\beta$\\
$T_3$ & optional $P$ & $P+2F$ & (2) & $\alpha=\phi$\\
$T_3$ & optional $P1$ & $P1+Q1+F$ & (5) & $x=\eta+a\phi$\\
$T_3$ & optional $G$ & $Q1+F+G$ & (5) & $z=\eta+a\phi+b\beta$\\
$T_3$ & optional $E$ & $E+Q+Q1$ & (5) & $e=\eta$\\
\midrule
$T_4$ & base $E,P,Q,P1$ & $P+2P1$; $E+P+P1$ & (1), (5) &
$x=e+a\alpha$\\
$T_4$ & optional $F$ & $P+Q+F$ & (2) &
$(\phi,\psi)=(\alpha,\beta)$\\
$T_4$ & optional $Q1$ & $Q+2Q1$; $E+Q+Q1$ & (1), (5) &
$y=e+b\beta$\\
$T_4$ & optional $G$ & $Q+P1+G$ & (5) & $z=e+a\alpha+b\beta$\\
\midrule
$T_5$ & base $E,P,Q,Q1$ & $Q+2Q1$; $E+Q+Q1$ & (1), (5) &
$y=e+b\beta$\\
$T_5$ & optional $F$ & $P+Q+F$ & (2) &
$(\phi,\psi)=(\alpha,\beta)$\\
$T_5$ & optional $P1$ & $P+2P1$; $E+P+P1$ & (1), (5) &
$x=e+a\alpha$\\
$T_5$ & optional $G$ & $P+Q1+G$ & (5) & $z=e+a\alpha+b\beta$\\
\bottomrule
\end{tabularx}
\caption{Complete cubic sufficiency routing, clauses $T_1$--$T_5$:
clause, optional box, mixed row, lemma and resolved restriction.}
\label{tab:cubic-routing}
\end{table}

\begin{table}[p]
\centering
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{1.35cm}
>{\raggedright\arraybackslash}p{2.25cm}
>{\raggedright\arraybackslash}p{2.55cm}
>{\raggedright\arraybackslash}p{1.45cm}Y@{}}
\toprule
Clause & Box handled & Cubic row used & Lemma part & Resolved generator or
restriction\\
\midrule
$T_6$ & base $P$; $Q1,G$ absent & local & local & $P[a]=a\alpha$\\
$T_6$ & optional $P1$ & $P+2P1$ & (1) & $x=\eta+a\alpha$\\
$T_6$ & optional $F$ & $P+2F$ & (2) & $\phi=\alpha$\\
$T_6$ & optional $Q$ & $Q+2F$ if $F$ & (2) &
$\beta=\psi$ if linked; otherwise an independent $q$-character\\
$T_6$ & optional $E$ & $E+P+P1$ if $P1$ & (5) &
$e=\eta$ if linked; otherwise the sole parity character\\
\midrule
$T_7$ & base $Q$; $P1,G$ absent & local & local & $Q[b]=b\beta$\\
$T_7$ & optional $Q1$ & $Q+2Q1$ & (1) & $y=\eta+b\beta$\\
$T_7$ & optional $F$ & $Q+2F$ & (2) & $\psi=\beta$\\
$T_7$ & optional $P$ & $P+2F$ if $F$ & (2) &
$\alpha=\phi$ if linked; otherwise an independent $p$-character\\
$T_7$ & optional $E$ & $E+Q+Q1$ if $Q1$ & (5) &
$e=\eta$ if linked; otherwise the sole parity character\\
\midrule
$T_8$ & base $F$; $P1,Q1$ absent & local & local &
$F[a,b]=a\phi+b\psi$\\
$T_8$ & optional $P$ & $P+2F$ & (2) & $\alpha=\phi$\\
$T_8$ & optional $Q$ & $Q+2F$ & (2) & $\beta=\psi$\\
$T_8$ & optional $G$ & $F+2G$ & (4) & $z=\eta+a\phi+b\psi$\\
$T_8$ & optional $E$ & $E+F+G$ if $G$ & (5) &
$e=\eta$ if linked; otherwise the sole parity character\\
\midrule
$T_9$ & base $P,Q,G$; $E$ absent & $P+2G$; $Q+2G$ & (3) &
$z=\eta+a\alpha+b\beta$\\
$T_9$ & optional $F$ & $P+Q+F$ & (2) &
$(\phi,\psi)=(\alpha,\beta)$\\
$T_9$ & optional $P1$ & $Q+P1+G$ & (5) & $x=\eta+a\alpha$\\
$T_9$ & optional $Q1$ & $P+Q1+G$ & (5) & $y=\eta+b\beta$\\
\midrule
$T_{10}$ & base $P1,Q1,F$; $E$ absent & $P1+Q1+F$ & (5) &
$x=\eta+a\phi$ and $y=\eta+b\psi$\\
$T_{10}$ & optional $P$ & $P+2F$ & (2) & $\alpha=\phi$\\
$T_{10}$ & optional $Q$ & $Q+2F$ & (2) & $\beta=\psi$\\
$T_{10}$ & optional $G$ & $P1+F+G$ & (5) &
$z=\eta+a\phi+b\psi$\\
\bottomrule
\end{tabularx}
\caption{Complete cubic sufficiency routing, clauses $T_6$--$T_{10}$;
continuation of Table~\ref{tab:cubic-routing}.}
\label{tab:cubic-routing-continued}
\end{table}
\endgroup

In $T_6,T_7,T_8$, the parenthetical independent case is not a missing
relation.  If the relevant connector box is absent, the corresponding primary
coordinate, or $E$ as the only parity box, is a direct factor of the generated
CRT subgroup and may be assigned its own character parameter.  Thus all
optional bits are covered, including absence as well as presence, and every
row of Table~\ref{tab:cubic-routing} ends in the common character normal form
(7.0).

The complete positive list is
\begin{quote}\small\ttfamily
02 03 04 05 06 07 0a 0b 0e 0f 14 15 16 17 1f
20 21 22 23 24 25 26 27 2a 2b 2e 2f 34 35 36 37
38 3a 3b 3c 3d 3e 3f 46 4e 4f 56 57 5e 5f
60 61 62 63 64 65 66 67 68 69 6a 6b 6c 6d 6e 6f
70 71 72 73 74 75 76 77 78 79 7a 7b 7c 7d 7e 7f.
\end{quote}
Each entry is hexadecimal and carries the prefix $0x$ understood.

The necessity witnesses in Section~\ref{sec:cubic} may be summarized by
\[
\begin{array}{c|c|c}
\text{terms}&\text{target}&\text{defect}\\
\midrule
N_1,N_3&\Z&\text{odd }p\text{-function on }P1,G\\
N_2,N_4&\Z&\text{odd }q\text{-function on }Q1,G\\
N_5&\Z&\text{odd function on }P1\\
N_6&\Z&\text{odd function on }Q1\\
N_7&\Z&\text{odd function on a surviving parity-one box}\\
N_8,N_9&C_2&1\text{ on }E,\ 0\text{ elsewhere}\\
N_{10}&C_2&1\text{ on }P1,\ 0\text{ elsewhere}.
\end{array}                                                   \tag{B.3}
\]
Formula (7.4) is verified by the same fixed truth table: every assignment
failing (7.1) satisfies at least one $N_i$, and each $N_i$ falsifies (7.1).
The witnesses in (B.3) then prove mathematical nonclosure for the whole term,
not merely for the listed finite masks.

The Boolean verification can also be organized without hexadecimal masks.
Split first on whether $G$ is selected.  If $G$ occurs without $F$, failure to
attach its $p$- or $q$-dependence gives $N_1$ or $N_2$.  If $F$ occurs, the
$F,G$ positive clause applies.  Next suppose $G$ is absent.  A selected $P1$
without either $P$ or $F$ gives $N_3$, and the exchanged condition gives
$N_4$.  Once both odd lines are considered, absence of their remaining axis
and cross attachments gives $N_5,N_6$, while absence of every parity-zero
connector gives $N_7$.  The only residual failures are mismatched parity
constants, exactly $N_8,N_9,N_{10}$.  This case split proves that the ten
negative terms cover the complement of the ten positive routes.

For the integer defects, choose an odd function supported on one opposite
pair.  A triple that can see it either contains the opposite argument and
cancels, or requires one of the boxes excluded by its $N_i$ term.  Since the
ambient CRT subgroup is finite, the nonzero map to $\Z$ cannot be a character.
For the $C_2$ defects, every relation that survives the missing-box conditions
contains the marked parity box an even number of times.  An ambient parity
character would have to agree on all parity-one boxes, whereas the witness does
not.  These observations verify both relation-annihilation and
noncharacterhood for each family.

\subsection{Quartic routing lists}

After removing $E$ and the 77 cubic masks, the generic masks closing at four
are
\begin{quote}\small\ttfamily
08 09 0c 0d 10 11 12 13 19 1b 1d 1e 28 29 2c 2d
30 31 32 33 39 40 41 42 43 44 45 47 48 49 4a 4b
4c 4d 50 51 52 53 54 55 58 59 5a 5b 5c 5d.
\end{quote}
The three omitted failures are $18,1a,1c$.  When $p=3$, the 40 masks closing
at four are
\begin{quote}\small\ttfamily
09 0d 10 11 12 13 19 1b 1d 1e 28 29 2c 2d 30 31
32 33 39 41 42 43 45 47 49 4a 4b 4d 50 51 52 53
54 55 58 59 5a 5b 5c 5d.
\end{quote}
The nine omitted failures are $08,0c,18,1a,1c,40,44,48,4c$.

The bridge masks are $1a=P\cup P1\cup Q1$ and
$1c=Q\cup P1\cup Q1$.  In the generic branch the sole critical mask is
$18=P1\cup Q1$.  In the prime-three branch the critical masks are
\[
 08,\ 0c,\ 18,\ 40,\ 44,\ 48,\ 4c,
\]
which decode exactly to the seven supports in (9.2).  This recovers the base
counts $77+46+2+1+1=127$ and $77+40+2+7+1=127$, where the final one is $E$.

The list is a routing index, not a second proof.  Membership in the cubic list
routes to Theorem~\ref{thm:cubic}; membership in a quartic list routes to the
generic graph or prime-three integral case of Theorem~\ref{thm:quartic}; the
remaining nine masks route to Propositions~\ref{prop:generic-critical},
\ref{prop:three-critical}, and~\ref{prop:bridges}.  Each route is uniform in
the primes and carries a defect at the preceding order.

\section{Reproducibility and assurance boundary}\label{app:replay}

All theorem proofs are contained in the preceding sections.  The companion
repository supplies exact-arithmetic, symbolic, manuscript and package audits.
They detect transcription, routing, endpoint, convention and software errors;
no finite replay is used to infer a statement for all primes.

\begin{table}[ht]
\centering
\small
\begin{tabularx}{\textwidth}{@{}lY@{}}
\toprule
Layer & Audited object\\
\midrule
Unit and local audits & Unit-support quotients, the UAG presentation, seven
CRT boxes, connector coverage and endpoint cases.\\
Skeleton audits & Symbolic Cubic and Quartic reductions, exact failure sets
and nine encoded mutations, with no sampled prime as a proof premise.\\
Binary audit & The $C_6$ slice obstruction, all 21 deep-support rows at
$n=30,42,70$, the Keleti--Kolountzakis lower-bound pair and four scope
mutations.  This is bounded assurance, not the uniform proof of
Section~\ref{sec:set-reconstruction}.\\
Repository gate & Required paths, source and license boundaries, Section 11,
the four reconstruction sources and six semantic mutation controls.\\
Manuscript gate & Title/PDF identity, bibliography closure, deck conventions,
claim boundaries, unresolved references and source isolation.\\
Isolation gates & Manifest-only and synthetic Git-index trees repeat the core or
full route without undeclared inputs.\\
\bottomrule
\end{tabularx}
\caption{Assurance layers and their roles.}\label{tab:assurance}
\end{table}

From the repository root, the reviewer first selects independently controlled
absolute Python and Git executables.  In a POSIX shell the standard routes are
\begin{verbatim}
PYTHON_ABSOLUTE=/absolute/path/to/python
GIT_ABSOLUTE=/absolute/path/to/git
trusted() {
  target=$1
  shift
  "$PYTHON_ABSOLUTE" -I -S -B scripts/runtime_bootstrap.py \
    --git-executable "$GIT_ABSOLUTE" --target "$target" -- "$@"
}
trusted scripts/verify.py --profile manifest
trusted scripts/verify.py --profile core
trusted scripts/verify.py --profile full
"$PYTHON_ABSOLUTE" -I -S -B -O scripts/runtime_bootstrap.py \
  --git-executable "$GIT_ABSOLUTE" --target scripts/verify.py -- \
  --profile full
trusted scripts/verify_manifest_only.py
trusted scripts/verify_git_checkout.py --profile full
\end{verbatim}
The equivalent PowerShell invocation and the exact runtime trust boundary are
recorded in \texttt{REPRODUCE.md}.  The displayed commands are the actual
bootstrap route: direct execution of a verifier is intentionally rejected.
The core route runs the unit, UAG, CRT, Skeleton and bounded binary checks.
Individual scripts write runtime JSON under \texttt{results/} and generated
presentations under \texttt{certificates/}; the stable aggregate is
\texttt{results/public\_package\_verification.json}.  The source manifest and
release attestation bind the distributed inputs and title-named PDF.

\subsection{Build and visual verification}

The title-named distributed PDF is produced from a clean source-only copy by
the repository's locked builder:
\begin{verbatim}
TOOL_CACHE_PARENT=/absolute/path/to/TectonicProject
TECTONIC_CACHE_ROOT="$TOOL_CACHE_PARENT/Tectonic/bundles"
trusted scripts/build_locked_pdf.py \
  --tectonic-executable /absolute/path/to/tectonic \
  --tectonic-release-archive /absolute/path/to/release.zip \
  --tectonic-cache-root "$TECTONIC_CACHE_ROOT" \
  --source-dir /absolute/path/to/clean/source \
  --output-dir /absolute/path/to/empty/output
\end{verbatim}
The resolved cache-root argument must end literally in
\path{TectonicProject/Tectonic/bundles}; the builder rejects any other
layout before compilation.
The tracked \texttt{pdf\_toolchain.\allowbreak lock.json} binds the Tectonic release asset,
executable and resource-bundle identity.  The tracked
\texttt{tectonic\_cache\_\allowbreak payloads.lock.json} enumerates a canonical closed
cache of 535 payloads by relative path, byte count and SHA-256; it contains
every resource read by a clean build, plus a conservatively retained locked
superset.  The wrapper rejects missing or extra payloads, symlinks,
junctions and other reparse points; verifies the closed payload tree both
before and after compilation; and then passes the locked bundle explicitly
together with \texttt{--only-cached}.  An empty cache can first be materialized
with \texttt{scripts/materialize\_locked\_tectonic\_cache.py}; in the current
freeze the clean build fetches 393 resources and the materializer explicitly
adds the other 142 locked entries.  That one online bootstrap must be followed
by the complete payload check, while accepted release builds are offline.  A
different executable, payload tree, bundle or
command fails closed.  A conventional
pdf\LaTeX/Bib\TeX{} build remains the independent cross-engine lane:
\begin{verbatim}
job=Autocorrelation_Phase_Lattices_on_Cyclic_Groups
pdflatex -halt-on-error -jobname="$job" main.tex
bibtex "$job"
pdflatex -halt-on-error -jobname="$job" main.tex
pdflatex -halt-on-error -jobname="$job" main.tex
\end{verbatim}
Two clean locked Tectonic builds are compared byte for byte.  The final PDF is
rendered independently and every page is inspected for clipping, overflow,
overlap, broken tables and unintended blank pages.  Extracted text is scanned
for unresolved references.  Every cited key must occur in the repository-local
\texttt{refs.bib}, every bibliography entry must be cited, and the four
reconstruction sources must retain their checked identifiers.

\subsection{Package and claim boundary}

The repository contains only manuscript source, verification code, generated
certificates and review documentation.  It redistributes no third-party paper
PDFs.  The bounded binary audit does not replace the all-prime exclusion proof.
The optional translation/reflection corollary keeps the analytical deck
oriented and changes only the output quotient.  Reproduction establishes
author-operated package coherence; it does not establish priority, independent
external reproduction, publication, journal acceptance or a DOI.

\section*{Data and code availability}
The theorem proofs are contained in this manuscript.  The
\href{https://github.com/aconsciousfractal/FCIG-Autocorrelation-Phase-Lattices-on-Cyclic-Groups}{companion repository}
is available at
\begin{center}
\small
\texttt{https://github.com/aconsciousfractal/FCIG-}\allowbreak
\texttt{Autocorrelation-Phase-Lattices-}\allowbreak
\texttt{on-Cyclic-Groups}.
\end{center}
It contains the exact-arithmetic checks, symbolic certificates,
source-boundary records and deterministic replay described in
Appendix~\ref{app:replay}.
Those artifacts are assurance layers rather than premises of the proofs.
Third-party full texts are not redistributed.

\section*{Acknowledgment of prior frameworks}
The Fourier monomial and Galois criteria used here are taken from
Casper--Orozco; the classical translation-invariant and global sixth-order
lines include Adler--Konheim and Gr\"unbaum--Moore.  The universal ambient
group belongs to the Konyagin--Lev framework.  Domokos supplies the
zero-sum generation criterion, including its non-closed-field,
Galois-stable-support form; the quotient-group/separating-atom language is
drawn from the separating-invariant literature.  Precise uses are identified
at the relevant statements.  The supportwise realization step here consists
of explicit Galois-equivariant lower-bound ratios and does not re-claim those
general criteria.

\section*{AI assistance and verification status}
This work involved substantial AI assistance using GPT-5.6 Sol via OpenAI
Codex, as reported by the author.  AI systems contributed to mathematical
exploration, candidate proof arguments, verification code, and manuscript
drafting and revision.  The author directed the research and is responsible
for the claims and source attributions.  The computational checks and AI
reviews are assurance evidence, not independent human peer review or an
end-to-end formal proof.  At the time of this Hexagon submission, the author
reports that no part of the contribution has been checked and understood
by a human.

\bibliographystyle{alpha}
\bibliography{refs}

\end{document}